\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\usepackage{orcidlink}
\hypersetup{colorlinks=true,allcolors=Navy,breaklinks=true,
  pdftitle={The integral unitary dual and Dirac series of U(p,q)},
  pdfauthor={Xiang Fan},
  pdfsubject={Arthur packets, the integral unitary dual and the Dirac series of U(p,q)},
  pdfkeywords={Unitary dual, Arthur packets, Dirac cohomology, graded Hecke algebras, ellipticity}}
\setlist{topsep=4pt,itemsep=2pt}
\AtBeginEnvironment{thebibliography}{\raggedright}
\AddToHook{cmd/bibitem/before}{\par\addvspace{3pt}}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}

\title[The integral unitary dual and Dirac series]{The integral unitary dual and Dirac series of $\mathrm U(p,q)$}
\author[Xiang Fan]{Xiang Fan\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{\href{mailto:fanx8@mail.sysu.edu.cn}{fanx8@mail.sysu.edu.cn}}
\date{}
\keywords{Unitary dual, Arthur packets, Dirac cohomology, graded Hecke algebras, ellipticity}

\begin{document}
\raggedbottom
\begin{abstract}
We prove Vogan's conjecture on Arthur packets for $\mathrm U(p,q)$
in every signature. Every irreducible unitary representation whose
infinitesimal character has integral coordinate differences belongs
to an Arthur packet. We also prove Vogan's conjecture
that weakly fair cohomological induction exhausts the unitary dual
on the weight lattice shifted by $\rho$. At each real infinitesimal
character we construct an exact, fully faithful functor to the Iwahori block of a split odd special
orthogonal group over a $p$-adic field. It preserves and reflects
unitarity and Arthur type on irreducibles.

We classify the Dirac series, proving the Dong--Wong conjecture
that each member is a weakly fair $A_{\mathfrak q}(\lambda)$.
Our graded multiplicity formula proves Huang's parity and
nonvanishing conjectures for irreducible unitary representations.
The even and odd parts of Dirac cohomology have no common
constituent, and nonvanishing is equivalent to ellipticity.

We answer Huang's recovery question within Arthur packets.
Fix the signature and infinitesimal character, and let $d$ count
the values occurring twice. The total ungraded Dirac cohomology is
independent of the packet, with each constituent occurring $2^d$
times. Suppose the total is nonzero. As the packet varies, the
largest number of its members with identical nonzero graded
cohomology is $2^d$ if disjoint pairs of consecutive values can
cover all repeated values, and $2^{d-1}$ otherwise.
\end{abstract}
\maketitle

\section{Introduction}

\emph{Arthur packets} for real reductive groups consist of unitary
representations \cite[Definitions~2.3.2--2.3.3, 3.7.5 and Corollary~4.6.1]{AIMV}.
Vogan \cite[seminar abstract]{Vogan} conjectured the converse at
integral infinitesimal character. We prove it for $\mathrm U(p,q)$,
where \emph{integrality} means that all coordinate differences are
integers \cite[\S2.1]{DHXZ}.

Nonzero \emph{Dirac cohomology} $H_D$ \cite[(1)--(2)]{DW}
forces integrality for $\mathrm U(p,q)$. We address two questions
of Huang \cite[pp.~268--269]{Huang2015}. Which irreducible unitary
representations $X$ have $H_D(X)\ne0$? How much does $H_D(X)$
determine about $X$?

\subsection*{The integral unitary dual}
Let $G:=\mathrm U(p,q)$, $K:=\mathrm U(p)\times\mathrm U(q)$ and
$n:=p+q>0$. Write the infinitesimal character $\Lambda$ as an unordered
tuple, with $\rho_n:=((n-1)/2,\ldots,(1-n)/2)$ for the trivial representation.
The stronger \emph{weight lattice condition} is
\begin{equation}\label{lattice}
                         \Lambda\in\rho_n+\mathbb Z^n.
\end{equation}

\begin{mainthm}\label{main}
An irreducible representation of $G$ with integral
infinitesimal character $\Lambda$ is unitary if and only if it
belongs to an Arthur packet.
\begin{enumerate}[label=(\arabic*),ref=\arabic*]
\item\label{case:good} Under \eqref{lattice} each such unitary representation is obtained by
cohomological induction from a unitary character in the
\emph{weakly fair range} \cite[Definition~2.2]{CH}.
\item\label{case:bad} If \eqref{lattice} fails, unitarity forces $p=q$.
Each such unitary representation is induced irreducibly from unitary determinant characters of complex general
linear groups and has a unique Arthur parameter up to equivalence.
\end{enumerate}
\end{mainthm}

Part~(\ref{case:good}) proves Vogan's conjecture on cohomological
induction as recorded by Trapa \cite[Conjecture~1.1]{Trapa}.
Example~\ref{ex:siegel} shows why \eqref{lattice} is necessary
even for $\mathrm U(3,3)$.

\subsection*{The Dirac series and ellipticity}
The \emph{Dirac series} consists of the irreducible unitary
representations $X$ with $H_D(X)\ne0$.
Dong and Wong \cite[Conjecture~1.3]{DW} predicted that all such
$X$ arise as in part~(\ref{case:good}) and satisfy two restrictions
on the multiplicities in $\Lambda$. Both follow from Theorem~\ref{main}
and the Huang--Pand\v zi\'c theorem \cite[Theorem~2.3]{HP}
(Corollary~\ref{dirac}).

Which weakly fair modules have nonzero Dirac cohomology?
Dong and Wong computed their \emph{Dirac index}
$\operatorname{DI}(X):=H_D^+(X)-H_D^-(X)$
\cite[(19) and Theorem~5.11]{DW}. The index determines the two
summands if they have no common constituent. Huang
\cite[Conjecture~10.3]{Huang2015} predicted this disjointness.
For split $F_4$, Ding, Dong and Yang found a unitary
counterexample \cite[Example~6.3]{DDY}, revisited in \cite[Example~6.5]{DW2}.

Let $\widetilde K$ be the pullback of the spin double cover under
the action of $K$ on the noncompact tangent space \cite[p.~840]{DW}.
For $pq=0$ use
$K\times\{\pm1\}$ with the genuine spin line in even degree.
Let $E_\gamma$ be the genuine irreducible of highest weight
$\gamma$ and $\rho_c$ the compact half-sum. Let $\mathcal R_{p,q}(\Lambda)$
consist of the rearrangements $\xi=(P\mid Q)$ of $\Lambda$ in two
strictly decreasing rows of lengths $p,q$. For a weakly fair module
$A=A_{\mathfrak q}(\lambda)$ the inducing data partition $\Lambda$ into unit-step
intervals $I_i$, one of length $p_i+q_i$ for each Levi block
$\mathrm U(p_i,q_i)$, as in \eqref{chain}. Assign $+$ to $p_i$ entries
of each $I_i$ and $-$ to the rest, with no value repeated under either sign.
Let $m(\xi)$ count the \emph{sign assignments} giving $P$ and $Q$
as the rows of plus and minus entries, respectively.

An irreducible representation is \emph{elliptic} if its character
is nonzero at some regular element of a compact Cartan subgroup.

\begin{mainthm}\label{formula}
The Dirac series of $\mathrm U(p,q)$ is the elliptic part of
its unitary dual. For every irreducible unitary $X$,
\[
              \operatorname{Hom}_{\widetilde K}
                        (H_D^+(X),H_D^-(X))=0.
\]
For every weakly fair $A=A_{\mathfrak q}(\lambda)$,
\[
        H_D(A)\cong\bigoplus_{\xi\in\mathcal R_{p,q}(\Lambda)}
                            m(\xi) E_{\xi-\rho_c}.
\]
The parity of each constituent is given by \eqref{sign}.
\end{mainthm}

Thus Huang's Conjectures~10.3 and~13.2 on parity and nonvanishing
on a fundamental Cartan \cite[pp.~262, 268, 273]{Huang2015} hold
for irreducible unitary representations of $\mathrm U(p,q)$.

\subsection*{What Dirac cohomology determines}
Huang observed that two inequivalent limits of discrete series
can have the same cohomology \cite[p.~268]{Huang2015}.
We determine the extent of this ambiguity within a packet.
Fix $\Lambda$ satisfying \eqref{lattice}. Write $\Pi_\psi(p,q)$
for an Arthur packet at $\Lambda$ and $d$ for the number of
distinct values occurring twice in $\Lambda$.

\begin{mainthm}\label{total}
As ungraded $\widetilde K$-modules,
\[
  \bigoplus_{X\in\Pi_\psi(p,q)} H_D(X)
   \ \cong\
  \bigoplus_{\xi\in\mathcal R_{p,q}(\Lambda)}
                         2^d E_{\xi-\rho_c}.
\]
Suppose $\mathcal R_{p,q}(\Lambda)\ne\varnothing$. As the packet
varies at $\Lambda$, the maximum number of distinct members of
one packet with identical nonzero graded Dirac cohomology is
$2^d$ if the support of $\Lambda$ contains disjoint pairs
$\{x,x+1\}$ covering all repeated values, and $2^{d-1}$ otherwise.
Without the grading the maximum is always $2^d$.
\end{mainthm}

Both maxima are attained with one copy of a single type.
In the absence of a matching, the two parities balance at every
type across each packet.

For $p,q>0$, Huang, Pand\v zi\'c and Vogan describe how Dirac
cohomology determines $A_{\mathfrak q}(0)$ at $\rho_n$
\cite[\S3, Corollary~5.12 and \S6]{HPV}.
Corollary~\ref{recovery} reconstructs a member of the Dirac series
from its set of types at any regular $\Lambda$, even across packets.
At singular characters it gives examples attaining the graded
bound $2^d$ for every $d\geqslant1$.

\subsection*{Unitarity and transfer to a split orthogonal group}
Given an \emph{Arthur parameter}, one can construct its packet by
induction. In the Jordan decomposition of Adams, Ionov, Mason-Brown
and Vogan \cite[Theorem~4.5.1]{AIMV}, a stable character identity
comes with an inclusion of the packet in the support of the
induced representations. Yang \cite[Theorem~1.1]{Yang} proves
equality of supports. For $\mathrm U(p,q)$ we use the explicit
formulas of M\oe glin and Renard \cite[Theorems~4.1 and~5.3]{MR}
and the comparison with microlocal packets by Arancibia Robert
and Mezo \cite[Theorem~11.1]{ARM}. The difficulty in
Theorem~\ref{main} lies in the reverse direction. Starting from
a unitary representation, one must find a parameter.

For a regular integral character the coordinates are real, since
their sum is integral. The gaps between successive coordinates
are at least one, so $\Lambda-\rho_n$ is dominant after sorting.
Salamanca-Riba's theorem then gives a cohomologically induced
module \cite[Definition~1.5 and Theorem~1.8]{SR}. At singular
characters on the weight lattice, Trapa
\cite[Remark~3.2, Theorems~6.1 and~7.9, Corollary~7.12]{Trapa}
determined vanishing and coincidences among the proposed modules.
If a gap exceeds one, the fundamental parallelepiped theorem of
Wong \cite[Theorem~1.1]{W} and, in general, Davis and Mason-Brown
\cite[Theorem~1.1 and the preceding paragraph]{DMB} gives cohomological
induction in the \emph{weakly good range} from a proper Levi subgroup. Singular tuples
with gaps only zero or one remain. For $\mathrm U(n,2)$, $n\geqslant3$,
Wong and Zhang \cite[Theorem~5.2]{WZ} obtained exhaustion on
the weight lattice in Trapa's \emph{mediocre range}
\cite[Definition~3.4 and Lemma~3.5(c)]{Trapa}. Each such module has
a weakly fair realization \cite[Theorem~9.1]{Trapa}. For the spherical case in arbitrary signature,
see the account of Barbasch's result in \cite[Remark~5.9]{WZ}.

The Siegel induction for $\mathrm{SU}(3,3)$ in
\cite[Example~6.1]{DW} lifts to a representation of $\mathrm U(3,3)$
with infinitesimal character $(1,1,0,0,-1,-1)$. This is why we
interpret a weight translate of $\rho$ in
\cite[Conjecture~1.2]{DW} using the character lattice of the
diagonal torus. Integral differences alone do not suffice.
In part~(\ref{case:bad}) a finite difference on each
antidiagonal of the Langlands multiplicity matrix recovers the
unique Arthur parameter (Lemma~\ref{lem:matrix}).

We transfer the problem to a split $p$-adic group.
At integral infinitesimal character, Deng, Huang, Xu and
Zhao compare packets for real unitary groups and $p$-adic classical
groups across pure inner forms, using Langlands parameters with
component group characters
\cite[Theorems~1.5, 1.9 and~1.11, with the hypotheses of \S1.3]{DHXZ}.
We do not assume their comparison theorems. The transfer needed
here must also detect the signs of invariant Hermitian forms.
We construct it for one real form at a time, at arbitrary real
infinitesimal character.

Suppose $p\geqslant q$ and put $h:=p-q$. Fix a real infinitesimal
character. Consider the finite-length \emph{Harish-Chandra modules}
\cite[p.~66, after Theorem~4.3]{BKr} annihilated by some power of
the corresponding central ideal.
On this category we construct
an exact, fully faithful functor to the \emph{Iwahori block} of a split
$\mathrm{SO}_{2m+1}$ over a $p$-adic field $F$, the category generated
by Iwahori-fixed vectors. It preserves and reflects unitarity on
simple objects. An irreducible object of that block with the prescribed
torus character up to signed permutations belongs to the image
exactly when its normalized \emph{Jacquet module}
\cite[\S2.2, p.~838]{AJ} for $\mathrm{GL}_1\times\mathrm{SO}_{2m-1}$
has no constituent
with $\mathrm{GL}_1$-character $|\cdot|_F^x$ for $x\leqslant h$
(Proposition~\ref{separation} and Theorem~\ref{transfer}).
Corollary~\ref{llc} gives the map on Langlands parameters.

We use a dual version of the tensor construction of Etingof,
Freund and Ma \cite[Theorem~4.3]{EFM}. At tensor degree equal to
the real rank, Ciubotaru and Trapa \cite[Theorem~1.0.1]{CT}
proved that their functor preserves irreducibility and unitarity
on irreducible spherical representations. For complex general
linear groups Chan and Wong
\cite[Theorem~1.1]{CW} proved compatibility with parabolic induction
and preservation of unitarity. For $\mathrm U(p,q)$ we let the
degree grow with a determinant twist. At a fixed character finitely
many compact types suffice to detect every simple module and
both signs of every indefinite invariant form on a simple module.
A difference identity for the two centers recovers the nilpotent
parts of the central operators even at singular characters.

Theorem~\ref{compare} identifies the image of each packet inside
a single packet on the split group. The converse presents an
extra difficulty. A representation in the image may lie in several
packets, and the given parameter on the split side need not
come from a real one. The difference $h$ contributes
$h$ prescribed endpoints to the torus data. The Jacquet module
condition fixes their signs. We separate the other intervals,
identify discrete series labels and compare translation to
singular characters with successive normalized Jacquet modules.
On the remaining general linear factors, induction by determinant
characters corresponds to induction by \emph{Speh representations}
\cite[\S2.3]{AM}.
The packet comparison holds at all real infinitesimal characters.
For Theorem~\ref{main}, integral differences put the image within
the scope of the unitary classifications of Atobe and M\'inguez
\cite[Theorem~1.1]{AM} and Lo \cite[Theorem~1.2]{Lo}.

\Needspace{10\baselineskip}
\subsection*{From the index to cohomology}
The following corollary of Theorem~\ref{main} includes the
multiplicity restrictions in \cite[Conjecture~1.3]{DW}.

\begin{cor}\label{dirac}
If $X$ belongs to the Dirac series of $\mathrm{U}(p,q)$, it has a weakly fair
realization $A_{\mathfrak{q}}(\lambda)$. Its intervals satisfy both conditions of
Dong and Wong \cite[Lemma~5.2, (28)]{DW}. No entry occurs more than
twice, and at most $\min(p,q)$ distinct entries occur twice.
\end{cor}
\begin{proof}
Write $\rho_n=\rho_c+\rho_{\mathrm{nc}}$ for the compact and noncompact
half-sums. Every spin weight belongs to $\rho_{\mathrm{nc}}+\mathbb{Z}^n$ by the
exterior algebra model. All $K$-weights of $X$ are integral. For any irreducible
$X$ and any highest weight $\gamma$ in $H_D(X)$, the
Huang--Pand\v zi\'c theorem \cite[Theorem~2.3]{HP} gives
\begin{equation}\label{hp-identity}
              w\Lambda=\gamma+\rho_c
\end{equation}
for some Weyl group element $w$.
Indeed, for $pq>0$ apply the theorem to $\mathrm{SU}(p,q)$.
Restriction preserves irreducibility since the central circle
acts by scalars and, together with $\mathrm{SU}(p,q)$, generates $G$.
The noncompact tangent space is unchanged. The two sides agree on
the center as well, since it acts trivially on the spin module at
the Lie algebra level and $\rho_c$ vanishes there.
In the compact case \eqref{hp-identity} is the highest weight formula.
See also \cite[Proposition~2.4]{Ren} for the reductive statement.

Thus $w\Lambda\in\rho_n+\mathbb{Z}^n$, a Weyl-invariant set.
Theorem~\ref{main} applies. Each of the two compact rows of $\gamma+\rho_c$
is strictly decreasing, which gives the two bounds. The chain
coordinates of Dong and Wong differ by the common shift $(n+1)/2$,
so the same bounds hold for them.
\end{proof}

Thus $H_D$ vanishes throughout each packet if $\mathcal R_{p,q}(\Lambda)$
is empty or \eqref{lattice} fails.

For weakly good induction, see Dong and Huang \cite{DH} for the
Dirac cohomology formula (also \cite[Theorem~3.2]{Wei}) and Dong
and Wong \cite[Proposition~4.1]{DW} for preservation of disjointness.
The latter computed the index in the weakly fair range
and noted disjointness in low rank
\cite[Lemma~5.6, Algorithm~5.9, Theorem~5.11 and Remark~5.13]{DW}.
For nonzero modules in the \emph{nice range} (both endpoints weakly
decreasing), Du \cite[Definition~2.3, Theorem~5.5 and Corollary~5.6 with its remark]{Du}
characterized nonvanishing of the index and, for at most three
blocks, of cohomology. Wei, Du, Zhang and Zhao classified the
Dirac series of $\mathrm U(n,2)$ and proved disjointness in the
fully supported scattered case
\cite[pp.~556, 561 and Theorems~4.12, 4.13 and~5.1]{Wei}.

Section~\ref{numerator} proves the multiplicity formula in
Theorem~\ref{formula} without using the transfer.
At equality in the Dirac inequality, the entire isotypic space
in the spin tensor product contributes to cohomology. We compute
the dimension of its multiplicity space by compact alternation.
A residue identity lets us interchange nested intervals. Cutting
at suitable levels then reduces the calculation to two equal
intervals. The same identity evaluates the sum of their
multiplicities over all signatures. It equals the sum of the
lower bounds from the index, so every bound is attained.
The argument also covers zero index coefficients.

The sum in Theorem~\ref{total} has a direct explanation. A
rearrangement puts one copy of each repeated value in each
row. For each such value there are two ways to assign these
copies to the inducing intervals. All $2^d$ choices contribute.
Keeping track of how a single exchange changes the grading
and the component group character gives the refinement in
Theorem~\ref{eqpacket}. A type has a single parity at any fixed
component group character, even across different members.
Weighting the members by their component group characters
gives vectors in the elliptic quotient summed over all ordered
signatures. Up to sign, the nonzero vectors form an orthogonal
basis indexed by splittings of $\Lambda$ into two regular
multisets (Theorem~\ref{exterior}).

\subsection*{Parametrization and counting}

The Hall inequalities \eqref{hall} identify the members of a
given packet in the Dirac series, and Proposition~\ref{packetcount}
counts them. Different packets can intersect. To obtain a
parametrization without repetitions (Theorem~\ref{classification}),
we associate a linear combination of signed involutions to each
list of intervals and signatures in Section~\ref{sec:clans}.
Order the terms by the dimensions of their flag orbits. The unique
term of largest dimension identifies the representation and detects
full support. Terms with no transpositions give the graded
Dirac multiplicities. At a character satisfying
\eqref{lattice}, the same construction recovers all Arthur
parameters of any given irreducible representation and so
decides its unitarity (Corollary~\ref{allpackets}).

Section~\ref{sec:fs} uses this description to count fully
supported members of the Dirac series up to determinant twist.
For fixed $q\geqslant2$ the count is eventually a polynomial in $p$
with leading term $(2^q-q-1)p^q/q!$ (Theorem~\ref{stability}).
For example, the number for $\mathrm U(p,3)$ is
$5+p+2\binom p2+4\binom p3$ for every $p\geqslant3$
(Corollary~\ref{smallrank}).

\section{Arthur packets for real unitary groups}\label{sec:real}

We work with finite-length Harish-Chandra modules of $K$-finite
vectors and identify real group representations up to infinitesimal
equivalence.
An irreducible module is unitary if it admits a positive definite
invariant Hermitian form. When fixing an infinitesimal character
of $G$, we assume it occurs on a nonzero Harish-Chandra module,
without assuming unitarity. We normalize parabolic induction and Jacquet modules.
We allow $\mathrm U(0,0)$ as a factor, with one representation
and one packet.

\subsection{Integral differences and the weight lattice}

The center of $G$ is a circle, so $\sum_i\Lambda_i\in\mathbb Z$.
Integrality of differences then makes all the $\Lambda_i$ real. Put
\[
 \lvert z\rvert_{\mathbb C}:=z\bar z,\qquad
 \chi_t(z):=(z/\lvert z\rvert)^t,\qquad
 \xi_{i,j}(z):=\chi_{i+j}(z)\lvert z\rvert_{\mathbb C}^{(i-j)/2}
             =z^i\bar z^{-j}
\]
for $z\in\mathbb C^\times$, $t\in\mathbb Z$ and real $i,j$
with $i+j\in\mathbb Z$.
Here $\lvert z\rvert$ denotes the ordinary complex modulus. The
middle expression defines $z^i\bar z^{-j}$ without a choice of
logarithm.

Let $X$ be irreducible with infinitesimal character $\Lambda$
of integral coordinate differences.
Restrict its Langlands parameter to $\mathbb C^\times$ and use
the standard representation of $\mathrm{GL}_n(\mathbb C)$.
Write $m_{ij}$ for
the multiplicity of $\xi_{i,j}$ in this restriction.
Conjugate duality gives $m_{ij}=m_{ji}$, and the row sum at $i$
is the multiplicity of $i$ in $\Lambda$. Thus $i-j\in\mathbb Z$
whenever $m_{ij}>0$. Together with $i+j\in\mathbb Z$, this puts
all coordinates in a single coset of $\mathbb Z$ in
$\frac12\mathbb Z$.

The description of the parameter space in
\cite[Lemmas~2.7, 2.10, 2.11 and Appendix~C]{DHXZ} distinguishes
two cases.
The sign of the conjugate self-dual character $\xi_{i,i}$ is
$(-1)^{2i}$. The required sign is $(-1)^{n-1}$.
The two signs agree precisely on $\rho_n+\mathbb Z^n$, the case of
\emph{good parity}. In the case of \emph{bad parity} every diagonal
multiplicity is even, since the corresponding multiplicity space
carries a nondegenerate alternating form. The off-diagonal terms also come in pairs. Thus $n=2r$,
the required sign is negative, and $\Lambda\in\mathbb Z^{2r}$.

In bad parity each off-diagonal pair and each pair of identical
diagonal characters comes from a $\mathrm{GL}_1(\mathbb C)$ factor
on a hyperbolic plane. There is no residual unitary group.
The centralizer has general linear factors for the off-diagonal
pairs and symplectic factors for the diagonal terms. It is connected,
so the parameter determines a single representation across the
pure inner forms, on $\mathrm U(r,r)$. Equivalently, in the real Langlands
classification we take $m_{ij}$ copies of $\xi_{i,j}$ for $i>j$
and $m_{ii}/2$ copies of $\xi_{i,i}$. The latter give the
tempered part by \cite[Theorem~2.1(1)--(5)]{AtTheta}. Each
off-diagonal pair comes from the two dual blocks in the standard
embedding of the Levi $L$-group. We use the quotient convention
of \cite[Theorem~11.198]{KV} and return to bad parity in
Section~\ref{sec:integer}.

\subsection{Intervals and cohomological induction}

We take Arthur packets in the microlocal sense of
Adams--Barbasch--Vogan. For an Arthur parameter $\psi$,
the representation indexed by $\xi$ lies in its packet if
$\chi^{\mathrm{mic}}_\psi(P(\xi))\ne0$, where $P(\xi)$ is the
corresponding simple perverse sheaf
\cite[Definitions~2.3.2--2.3.3 and 3.7.5]{AIMV}. We take parameters
up to conjugacy by the dual group and write $\Pi_\psi(p,q)$
for the packet on the given $\mathrm U(p,q)$. By
\cite[Theorem~11.1]{ARM} we may use the endoscopic packet
formulas below.

Write $S_b$ for the irreducible algebraic representation of
$\mathrm{SL}_2(\mathbb C)$ of dimension $b$. For unitary groups an Arthur
parameter is determined by its restriction to
$\mathbb C^\times\times\mathrm{SL}_2(\mathbb C)$
\cite[\S2]{MR}. At real infinitesimal character its summands are
$\chi_t\boxtimes S_b$. Indeed a nontrivial unitary radial power would
give a nonreal coordinate. The contribution of a summand is the interval
\begin{equation}\label{eq:interval}
 I(t,b):=\left\{\frac{t+b-1}{2},\frac{t+b-3}{2},\ldots,
                         \frac{t-b+1}{2}\right\}.
\end{equation}
We always take unions of these intervals with multiplicities.
For a summand the good parity condition is $t+b\equiv n\pmod2$.
Every summand of the other parity occurs with even multiplicity.
When the coordinate differences are integral all summands have
the same parity.

First suppose all summands have good parity. Order the pairs $(t_i,b_i)$
by decreasing $t_i$, breaking ties by decreasing $b_i$.
Choose $p_i,q_i\geqslant0$ with $p_i+q_i=b_i$ and totals $p,q$.
This gives a parabolic subalgebra
$\mathfrak q=\mathfrak l\oplus\mathfrak u$ stable under the Cartan
involution. Its real Levi subgroup $L_{\mathfrak q}$ has ordered factors
$\mathrm U(p_i,q_i)$. These block lists exhaust the Cartan-stable
parabolics up to $K$-conjugacy. Indeed, each subspace in the
defining flag is stable under $\operatorname{diag}(I_p,-I_q)$,
so it splits into its intersections with the two eigenspaces.
Choose orthonormal bases adapted to the two resulting flags.
Every character of a block is an integral power of its determinant,
since the special unitary subgroup is connected and has perfect
Lie algebra.

We take the roots in $\mathfrak u$ to run from earlier to later blocks.
On block $i$ the half-sum of these roots is
$c_i:=\rho(\mathfrak u)_i=(n-b_i)/2-\sum_{j<i}b_j$.
The inducing character $\lambda$ has determinant exponent
\begin{equation}\label{eq:det}
 k_i:=\frac{t_i+b_i-n}{2}+\sum_{j<i}b_j,
 \qquad k_i+\rho(\mathfrak u)_i=\frac{t_i}{2}.
\end{equation}
Indeed, the infinitesimal character on this block is
$k_i+c_i+\rho_{b_i}$, whose center must be $t_i/2$.
This forces the plus sign before $\sum_{j<i}b_j$ in \eqref{eq:det},
as in \cite[(2.1), Definition~2.2 and Theorem~2.3]{CH}
and, in the regular case, \cite[\S3.1, p.~30]{DHXZ}.
The minus sign printed in \cite[(4-2)]{MR} would shift
the center by $-2\sum_{j<i}b_j$. This correction leaves the translation
in the proof of \cite[Theorem~4.1]{MR} unchanged. Replacing
$t_i+T_i$ by $t_i$ still subtracts $T_i/2$ on block $i$.

Writing $I_i$ in increasing order, we have
\begin{equation}\label{chain}
 I_i:=[v_i,w_i],\qquad w_i-v_i=b_i-1,\qquad
 (v_i+w_i)/2=k_i+c_i=t_i/2 .
\end{equation}
Conversely, under \eqref{lattice} every ordered decomposition of
$\Lambda$ into unit-step intervals gives integral $k_i$. The data
are in the weakly fair range precisely when the centers
$t_i/2$ decrease weakly. We use the tie convention only
to list the packet members.
In the \emph{good range} every entry of an earlier interval is strictly
larger than every entry of a later one.
Write $A_{\mathfrak q}(\lambda)$ for cohomological induction
in degree $\dim(\mathfrak u\cap\mathfrak k)$, where $\mathfrak k$ is the
complexified Lie algebra of $K$. In the normalization of Adams,
Ionov, Mason-Brown and Vogan \cite[\S2.5]{AIMV} the input is
$\lambda\otimes\rho(\mathfrak u)$ on the double cover of the Levi.
The half-sum character is unitary on the real Levi. By the packet
formula of M\oe glin and Renard \cite[\S4, Theorem~4.1]{MR},
the nonzero modules so obtained are irreducible and constitute
the packet on $\mathrm U(p,q)$ without repetitions for this order.
More generally, in Trapa's mediocre range the induction
is concentrated in the indicated degree and is irreducible
unitary or zero \cite[Theorem~3.1(b), Definition~3.4 and Lemma~3.5]{Trapa}.
In interval terms this condition says that no later interval has
both endpoints strictly larger than the corresponding endpoints
of an earlier one. It includes the weakly fair range.

On the real side the component group is
$\pi_0 Z_{\widehat G}(\operatorname{im}\psi)$, as in
\cite[\S1]{MR}. In good parity each distinct summand contributes
one orthogonal group on its multiplicity space, hence one
component sign given by the determinant. Pull the character
$\epsilon_X$ of a packet member $X$ back to the product of
the sign groups on the rows. The generators for identical
summands have the same image. We use the Whittaker datum of
M\oe glin and Renard \cite[Remark~4.5]{MR}. By \cite[(1-3), Theorem~4.1 and
Proposition~4.4]{MR}, the value on the generator $g_i$ for row
$i$ is
\begin{equation}\label{realcharacter}
             \epsilon_X(g_i)=
             (-1)^{b_i\sum_{j<i}b_j+q_i+\binom{b_i}{2}}.
\end{equation}

In general let $\psi_0$ be the sum of the good-parity
summands. Take half the copies of each remaining summand and
let $r$ be their total dimension. By M\oe glin and Renard
\cite[Theorem~5.3]{MR}, the packet is empty if $r>\min(p,q)$.
Otherwise its members are the irreducible parabolic inductions
of
\[
     \boxtimes_i(\chi_{t_i}\circ\det)\boxtimes X_0,\qquad
           X_0\in\Pi_{\psi_0}(p-r,q-r),
\]
where the product runs over the halved list and the general
linear factors are $\mathrm{GL}_{b_i}(\mathbb C)$. In particular
a parameter entirely of bad parity gives a single representation
on $\mathrm U(r,r)$.

\paragraph{Tensoring a cohomologically induced module.}
We will use the same tensor identity for discrete series and
for the passage to singular infinitesimal characters.
Fix the Levi signatures in \eqref{chain}. For a finite-dimensional
algebraic module $E$ of the complex Levi, write
\[
  \mathcal{A}(E):=\sum_j(-1)^{j-\dim(\mathfrak{u}\cap\mathfrak{k})}[\mathcal{L}_j(E)]
\]
for the Euler class of the cohomological induction functors $\mathcal{L}_j$.
For the character in \eqref{chain} we write $\mathcal{A}(I_1,\ldots,I_s)$.
In the weakly fair range this is $[A_{\mathfrak{q}}(\lambda)]$, possibly zero.
For the standard representation $V$ of $G$ one has
\begin{equation}\label{euler}
  [V^{\vee}]\mathcal{A}(E)
      =\sum_j\mathcal{A}(E\otimes V_j^{\vee}),
\end{equation}
where $V_j$ is the standard module of Levi block $j$. To see this,
use left induction from the opposite parabolic with the determinant
twist $\bigwedge^{\mathrm{top}}\mathfrak{u}$ \cite[\S3]{Trapa}.
The tensor identity \cite[Theorem~2.103]{KV} applies to both
algebraic induction and the Bernstein functor. It extends to the
derived functors since tensoring by a finite-dimensional module
has an exact right adjoint and hence preserves projectives. Restriction of
$V^{\vee}$ to the opposite parabolic has successive quotients $V_j^{\vee}$
with trivial nilradical action. The formula follows by additivity of
Euler classes.

\subsection{Recovering the parameter in bad parity}

\begin{lemma}\label{lem:matrix}
In bad parity a representation with matrix $(m_{ij})$ belongs to
an Arthur packet if and only if
\begin{equation}\label{eq:matrix}
  m_{ij}\in2\mathbb Z\quad\text{for all }i,j,\qquad
  m_{ij}\leqslant m_{i-1,j+1}\quad\text{if }i-j\geqslant2 .
\end{equation}
When it exists, the Arthur parameter is unique up to equivalence.
\end{lemma}

\begin{proof}
Suppose first that $X$ belongs to the packet of $\psi$. As its
only member, $X$ has the associated Langlands parameter,
whose restriction is
\[
   \phi_\psi(z)=\psi\bigl(z,\operatorname{diag}(
          \lvert z\rvert_{\mathbb C}^{1/2},
          \lvert z\rvert_{\mathbb C}^{-1/2})\bigr)
\]
\cite[(2.5) and the discussion following Theorem~1.11]{DHXZ}.
Indeed, the intersection complex attached to $\phi_\psi$ has
nonzero microlocal multiplicity along the conormal to its own
orbit. Its Langlands packet therefore lies in the Arthur packet,
which here consists of just $X$. Now a pair of identical
summands $\chi_t\boxtimes S_b$ gives two copies of
$\chi_t\lvert\cdot\rvert_{\mathbb C}^{(b+1-2k)/2}$ for each
$1\leqslant k\leqslant b$. These add two to each entry $(i,t-i)$
with $i\in I(t,b)$.
On each antidiagonal the intervals are nested about the same center.
This proves necessity. Conversely, for each $i\geqslant j$ put
\[
             \frac{m_{ij}-m_{i+1,j-1}}{2}
          \quad\text{copies of }(i+j,i-j+1)
\]
in the halved list. These numbers are nonnegative integers by
\eqref{eq:matrix}. Doubling the list gives a parameter
of the required sign, since the multiplicity space of each
summand now admits a nondegenerate alternating form.
Telescoping recovers $m_{ij}$ for $i\geqslant j$, and symmetry
recovers the rest. The list is forced, and the connected centralizer
identifies the representation uniquely.
\end{proof}

\begin{example}\label{ex:siegel}
For $r\geqslant1$ take the Siegel parabolic of $\mathrm U(r,r)$ with Levi
$\mathrm{GL}_r(\mathbb C)$ and induce $\chi_t\circ\det$ with
$t\equiv r+1\pmod 2$. By \cite[Theorem~5.3]{MR} this is the unique
member of the packet for $(\chi_t\boxtimes S_r)^{\oplus2}$. Its infinitesimal
character consists of two copies of $I(t,r)$ and has bad parity.
Lemma~\ref{lem:matrix} proves uniqueness of the parameter.
No character of the Levi of a Cartan-stable parabolic can produce this infinitesimal character by cohomological induction,
since the shift in \eqref{eq:det} would require a nonintegral
determinant exponent.

On the Levi in $\mathrm{SU}(r,r)$ the inducing character becomes
$\operatorname{sgn}(\det)^{r+1}$, since the Levi determinant is
then real. Restriction commutes with this induction because the
determinant of the parabolic in $\mathrm U(r,r)$ covers the circle via
$z\mapsto z/\bar z$ and the two parabolics have the same
unipotent radical. At $r=3$ and $t=0$ the restriction is the first
representation in the example of Dong and Wong
\cite[Example~6.1, pp.~856--857]{DW}. Before restriction the
infinitesimal character is $(1,1,0,0,-1,-1)$.
\end{example}

\section{A fully faithful functor to the Iwahori block}\label{functor}

Interchanging the compact factors if necessary, assume $p\geqslant q$
and write $h=p-q$ as above. We first construct an action of a graded Hecke
algebra on a single $K$-isotypic component of a tensor product.
The essential point is to recover all invariant operators on this
space, including the nilpotent parts of the central operators.
This will give full faithfulness on each generalized block. We
then compare translation and parabolic induction on the two sides.
No integrality assumption on the coordinate differences is needed.

\subsection{The graded Hecke action}
Put $V:=\mathbb C^n$, $J:=\operatorname{diag}(I_p,-I_q)$ and
$\mathfrak g:=\mathfrak{gl}_n(\mathbb C)$. Write
$\mathfrak g=\mathfrak k\oplus\mathfrak p$ for the eigenspaces of
$\operatorname{Ad}J$ for $+1$ and $-1$, respectively. Choose an
auxiliary parameter $L\in h/2+\mathbb Z$ and put
\[
       D:=2L+1,\quad a_+:=\frac{D+h+1}{2},\quad a_-:=\frac{D-h-1}{2},
       \qquad \chi:=\det^{-a_+}\boxtimes\det^{-a_-}.
\]
The difference $a_+-a_-=h+1$ compensates for the unequal sizes of
the compact factors in the last Hecke relation. Set
\[
    T_m:=(V^{\vee})^{\otimes m},\qquad
    \mathcal{F}_m(X):=\operatorname{Hom}_K(\chi,X\otimes T_m).
\]
We realize $\chi$ on $\mathbb C$ and identify this space with
the $\chi$-isotypic component by evaluation at $1$.
At character $\Lambda$, comparison on scalar matrices forces
\begin{equation}\label{m}
  m=p a_++q a_-+\sum_j\Lambda_j
   =\frac{nD+h(h+1)}{2}+\sum_j\Lambda_j,\qquad x_j:=L+\Lambda_j.
\end{equation}
We take $m\geqslant0$ and increase $L$ as needed, always keeping
\eqref{m} in force. For $\mathrm U(0,0)$, $\mathcal F_0$ is the
identity and $\mathcal F_m=0$ for $m>0$.

Let $\mathbb{H}_m$ be the \emph{graded Hecke algebra} of type $C_m$ with
parameter one, with $\mathbb{H}_0:=\mathbb{C}$. The positive roots are $e_i\pm e_j$ for $i<j$ and
$2e_i$. The algebra is generated by the group algebra of the signed
permutation group $W_m$, with basis $t_w$, and the polynomial algebra
on $u_i:=u(e_i)$, where $u$ is linear. Write $s_i:=s_{e_i-e_{i+1}}$
for $i<m$. For a simple root $\alpha$ the cross relation is
\[
 t_{s_\alpha}u(\xi)-u(s_\alpha\xi)t_{s_\alpha}
       =\langle\xi,\alpha^\vee\rangle.
\]
For real $\xi$ the Barbasch--Moy conjugate-linear anti-involution
\cite[Remark~8.5]{Ci} takes the following form. Expanding
$-t_{w_0}u(w_0\xi)t_{w_0}^{-1}$ along a reduced expression for
the longest element $w_0$ gives one term for each positive root.
Thus
\[
 t_w^*=t_{w^{-1}},\qquad
 u(\xi)^*=-u(\xi)+\sum_{\alpha>0}\langle\xi,\alpha^\vee\rangle t_{s_\alpha}.
\]
Write $P_{ij}$ for the flip of tensor factors $i,j$, and $J_i$ for $J$
on factor $i$. Number the tensor factors starting with $X$ in slot zero.
For the trace pairing put $\Omega:=\sum_{a,b}E_{ab}\otimes E_{ba}$.
A subscript $ij$ indicates the factors on which this tensor acts.

\begin{prop}\label{act}
The following operators make $\mathcal F_m$ an exact functor from
Harish-Chandra modules to finite-dimensional $\mathbb{H}_m$-modules.
\begin{equation}\label{action}
  t_{s_i}=-P_{i,i+1},\qquad t_{s_{2e_m}}=J_m,\qquad
  u_i=\Omega_{0i}+\sum_{j<i}P_{ji}+\frac{n-D}{2}.
\end{equation}
It takes unitary modules to modules with a positive definite
$*$-invariant Hermitian form. For any finite list of nonzero modules on
which the scalar matrices act by characters, all images are nonzero for
every sufficiently large $L$, with $m$ chosen separately by \eqref{m}.
\end{prop}
\begin{proof}
The operators preserve the $\chi$-isotypic space. Admissibility
gives finite dimension and compactness of $K$ gives exactness.
To prove nonvanishing, choose a $K$-type $E$ in each module.
For large $L$, the highest weights of $\chi^{-1}\otimes E$ on both
factors of $K_{\mathbb{C}}$ have nonnegative entries, of total sum $m$.
Schur--Weyl duality on each factor \cite[Theorem~9.1.2]{GW}
places $\chi^{-1}\otimes E$ in $V^{\otimes m}$, giving a nonzero
vector in $\mathcal{F}_m(X)$.

Let $C_i$ be the trace Casimir for the diagonal action in slots $0,\ldots,i$.
Its value on $V^{\vee}$ is $n$, and $\Omega_{ji}=P_{ji}$ for $0<j<i$.
Thus $2u_i=C_i-C_{i-1}-D$. These Casimirs commute since $C_i$ is central in the diagonal
action on the first $i+1$ slots. The operators $-P_{i,i+1}$ and
$J_m$ satisfy the signed permutation relations. Interchanging slots in
\eqref{action} gives the type $A$ cross relations. In particular $(-P_{i,i+1})u_i-u_{i+1}(-P_{i,i+1})=1$.
The last reflection commutes with $u_i$ for $i<m$. To check its
remaining relation we express the compact part of $\Omega_{0i}$ in
terms of signed permutations.

Decompose $\Omega=\Omega_{\mathfrak{k}}+\Omega_{\mathfrak{p}}$. On the $\chi$-space, replace
the action of $Y\in\mathfrak{k}$ in slot zero by
$d\chi(Y)-\sum_{j=1}^m Y^{(j)}$. This substitution is valid after
moving the operator on $X$ to the right. Since $E_{ba}$ acts on
$V^{\vee}$ by $-E_{ab}$, this gives
\[
 (\Omega_{\mathfrak{k}})_{0i}=\frac{D-n}{2}+\frac{J_i}{2}
      -\frac{1}{2}\sum_{j\ne i}(1+J_iJ_j)P_{ji}.
\]
Indeed, the character and the term $j=i$ give $a_+-p$ and $a_--q$
on the two $J$-eigenspaces. For $j\ne i$ only factors with equal
$J$-eigenvalues are interchanged. Consequently
\begin{equation}\label{star}
 u_i=(\Omega_{\mathfrak{p}})_{0i}+\frac{J_i}{2}+
 \frac{1}{2}\sum_{j<i}(1-J_iJ_j)P_{ji}
 -\frac{1}{2}\sum_{j>i}(1+J_iJ_j)P_{ji}.
\end{equation}
For $i=m$ the first term and the flip terms anticommute with $J_m$.
This proves $J_m u_m+u_mJ_m=1$.
The sum of the terms following $(\Omega_{\mathfrak p})_{0i}$ in \eqref{star} is
$\tfrac{1}{2}\sum_{\alpha>0}\langle e_i,\alpha^\vee\rangle t_{s_\alpha}$.
Take an orthonormal trace basis of the real noncompact part, consisting
of Hermitian matrices. Each acts skew-adjointly on a unitary $X$ and
self-adjointly on $V^{\vee}$ for its standard positive metric.
Thus $(\Omega_{\mathfrak p})_{0i}$ is skew-adjoint and the remaining terms
are self-adjoint. The tensor metric restricts to the required form.
\end{proof}

\subsection{The invariant operators}

\begin{lemma}\label{invariants}
The action of
$\mathcal B:=(U(\mathfrak g)\otimes\operatorname{End}T_m)^K$
on $\mathcal F_m(X)$ is generated by the Hecke action and the
action of the center of $U(\mathfrak g)$ on $X$.
\end{lemma}
\begin{proof}
Filter $U(\mathfrak{g})$ by
the number of factors from $\mathfrak{p}$. By the Poincar\'e--Birkhoff--Witt
theorem we may put symmetrized $\mathfrak{p}$-monomials on the left and words
$Y_1\cdots Y_b$ from $\mathfrak{k}$ on the right. On the $\chi$-space such a
word acting on $X$ can be replaced by
\[
    (d\chi(Y_b)-Y_b^{T_m})\cdots(d\chi(Y_1)-Y_1^{T_m}).
\]
The order reverses because the operators on $X$ commute with the
tensor operators. This $K$-equivariant linear substitution reduces
the leading symbols to $(S(\mathfrak{p})\otimes\operatorname{End} T_m)^{K_{\mathbb{C}}}$.

Evaluate symbols by the trace pairing at
$Z=\left(\begin{smallmatrix}0&A\\ B&0\end{smallmatrix}\right)$.
Apply the first fundamental theorem \cite[Theorem~5.2.1]{GW}
to each factor of $K_{\mathbb C}=\mathrm{GL}_p\times\mathrm{GL}_q$.
Taking the multilinear part expresses the polarized symbols as sums
of complete contractions. Each off-diagonal block of $\mathfrak{p}$ contributes one vector and
one covector, of opposite $J$-eigenvalues.
Contractions pair a vector with a covector of the same eigenvalue.
Hence each component is a cycle or a path from a tensor input to a
tensor output, possibly of length zero.

Up to a sign, the paths are compositions of the projections
$(1\pm J_i)/2$ and $-Z^{\mathsf t}$, followed by a permutation of the
outputs. These lift to Hecke operators by \eqref{star}, since
$-Z^{\mathsf t}$ is the symbol of $(\Omega_{\mathfrak{p}})_{0i}$ on a dual
factor. A cycle of length $2d$ contributes
$\operatorname{tr}((AB)^d)$. It lifts to the central
symmetrization of the invariant polynomial $Z\mapsto\operatorname{tr}(Z^{2d})/2$
on $\mathfrak{g}$, acting on $X$. Terms containing a $\mathfrak{k}$ factor in this
lift have smaller $\mathfrak{p}$-degree. Subtracting products of the lifts thus
lowers the degree, since $[\mathfrak{p},\mathfrak{p}]\subset\mathfrak{k}$. Induction proves generation
by the Hecke operators and the center acting on $X$.
\end{proof}

\subsection{The two centers and full faithfulness}

The cycle contractions above can be recovered from the Hecke
center, even if the infinitesimal character acts with nilpotent
part. We give the argument since it also computes the support in
the target. For a polynomial $P$ let $Z_P$ be the central element
with Harish-Chandra polynomial
$\sum_{j=1}^n P(L+\tfrac12+\Lambda_j)$, and write $Z_P^{[i]}$ for
its action in slots $0,\ldots,i$ together.

\begin{lemma}\label{telescoping}
Let $P_k$ be the unique odd polynomial satisfying
\[
             P_k(t+1/2)-P_k(t-1/2)=t^{2k}\quad (k\geqslant0).
\]
On $\mathcal F_m(X)$ one has
\begin{equation}\label{zformula}
                  Z_{P_k}^{[0]}+\sum_{j=1}^hP_k(j)=\sum_{i=1}^m u_i^{2k}.
\end{equation}
Fix a real generalized infinitesimal character with
$L+\tfrac12+\Lambda_j>0$ for every $j$. For each finite-length
module $X$ with this generalized character and each
$z\in Z(U(\mathfrak g))$, there is a $P_{X,z}\in Z(\mathbb{H}_m)$
whose action on $\mathcal F_m(X)$ agrees with that of $z$ on
the factor $X$.
\end{lemma}

\begin{proof}
The difference operator in the statement takes odd polynomials
bijectively to even ones, by triangularity. On any tensor product
we have
\[
                    Z_{P_k}^{[i-1]}-Z_{P_k}^{[i]}=u_i^{2k}.
\]
Indeed this is an identity in
$U(\mathfrak g)\otimes\operatorname{End}V^\vee$ for the two slots
consisting of the previous tensor product and the new factor.
To verify it, take a Verma module of generic infinitesimal character
$\lambda$ tensored with $V^\vee$. Its Verma filtration splits by
the distinct central characters $\lambda-e_j$. On that summand
the left side equals $(L+\lambda_j)^{2k}$, while
$u_i=-L-\lambda_j$ by the Casimir difference. The matrix entries in a fixed
Poincar\'e--Birkhoff--Witt basis of the Verma module are polynomial
in the highest weight. Thus the identity holds on every Verma module and descends
to each finite-dimensional simple quotient.
These detect every element of $U(\mathfrak g)$, since matrix
coefficients of rational $\mathrm{GL}_n$-modules span the regular
functions, which separate jets at the identity.

We claim that $Z_{P_k}^{[m]}$ acts on the $\chi$-space as
$-\sum_{j=1}^h P_k(j)$. In fact it suffices to check this on the
$\chi$-lines of minimal principal series induced from $\chi|_M$
and all split twists, where $M$ is the compact part of the
minimal Levi. To see this, modulo the left ideal generated by
$Y-d\chi(Y)$, $Y\in\mathfrak k$, represent an invariant operator
by an invariant symmetrized polynomial in $\mathfrak p$. This
follows from the Poincar\'e--Birkhoff--Witt theorem and compact averaging. Normalize the inducing
section on $K$ to be $\chi$. Evaluation of the operator at $1$
is polynomial in the split parameter, with top part given by
restriction of the top symbol to the split Cartan. Indeed in
Iwasawa coordinates only derivatives on the split exponential
can supply the top degree, and the projection to the split
summand is orthogonal for the trace pairing. This restriction
is injective on $S(\mathfrak p)^K$, since the cycle generators
restrict to the power sums in the squares of the split coordinates
and every pair of generic rectangular blocks is conjugate to a
split diagonal pair over $\mathbb C$. For the last assertion
diagonalize the product on the smaller space and use the kernel
of the map to that space as a complement on the larger one.

In these principal series the two entries of each pair sum to $-D$.
The compact $\mathrm U(h)$ has character $\det^{-a_+}$, with
$a_+=(D+h+1)/2$. After shifting by $L+1/2$ the paired entries
cancel by oddness, and the remaining entries are $-1,\ldots,-h$.
This proves the claim. Telescoping gives \eqref{zformula}.

The first $n$ identities recover all odd power sums of degrees
$1,3,\ldots,2n-1$ in the shifted coordinates $t_j=L+1/2+\Lambda_j$.
The Jacobian of these sums in the elementary symmetric functions
of the $t_j$ is a nonzero constant times
$\prod_{i<j}(t_i+t_j)$. For distinct entries this follows by dividing the two Vandermonde
determinants. The resulting polynomial identity extends to
repeated entries.
Since all $t_j$ are positive, the Jacobian is nonzero even at a
singular character. The formal inverse expresses every central
generator as a power series in the differences of the odd sums
from their values at the character. Each difference acts by zero
on every composition factor of $X$, so a product of $\ell$ differences
annihilates $X$ if $X$ has length $\ell$. Keeping terms of degree less
than $\ell$ and using \eqref{zformula} gives $P_{X,z}$.
The truncation order may depend on the module. For $X$ and $Y$
one obtains a common truncation by applying this argument to
$X\oplus Y$.
\end{proof}

\begin{prop}[Full faithfulness]\label{separation}
Fix a real generalized infinitesimal character. For every sufficiently
large $L$, $\mathcal F_m$ is fully faithful on its finite-length
category and induces a bijection of submodule lattices on each
object. On simple objects it preserves and reflects unitarity.
\end{prop}
\begin{proof}
There are finitely many simple objects at the fixed character by
the Langlands classification. Choose $L$ so as to detect them all
and to satisfy Lemma~\ref{telescoping}. Thus the functor is exact
and detects zero objects.

We first recover submodules, then homomorphisms. Put
$\mathcal A=U(\mathfrak g)\otimes\operatorname{End}T_m$.
If $W\subseteq\mathcal F_m(X)$ is a Hecke submodule, then
$\mathcal A W=X_W\otimes T_m$ for a submodule $X_W$ of $X$, by
the matrix units and connectedness of $K$. Projecting to the
$\chi$-space gives
\[
              \mathcal F_m(X_W)=\mathcal A^K W=W .
\]
Indeed for $w\in W$ the $\chi$-projection of $aw$ is the compact
average of $a$ applied to $w$, and Lemmas~\ref{invariants}
and~\ref{telescoping} identify the image of $\mathcal A^K$ with
the Hecke action. In the other direction
$X_{\mathcal F_m(Y)}\subseteq Y$ with quotient of zero image,
hence equality.

Given a Hecke homomorphism $\mathcal F_m(X)\to\mathcal F_m(Y)$,
apply the submodule correspondence for $X\oplus Y$ to its graph.
The resulting submodule projects isomorphically onto $X$, since
the kernel and cokernel have zero image. The lifted submodule is
therefore the graph of a unique homomorphism $X\to Y$. This proves full faithfulness.

For the last assertion take the $K$-finite Hermitian dual $X^h$.
Its infinitesimal character is unchanged, since the adjoint on the
Lie algebra is $A\mapsto J\overline{A}^{\mathsf t}J$ and the
character is real. The pairing with $X^h$ tensored with the
ordinary metric on $T_m$ is perfect on the two $\chi$-spaces.
Calculation \eqref{star} gives
$\mathcal F_m(X^h)\cong\mathcal F_m(X)^h$. Thus if the image
of a simple module is unitary then $X\cong X^h$. By Schur's lemma
this gives a nondegenerate invariant Hermitian form unique up to
real scalar. If indefinite, fix a positive and a negative vector,
each in a single $K$-isotypic component. The form there is the
ordinary positive metric on the $K$-type times a Hermitian form
on its multiplicity space. For large $L$ both $K$-types occur in $\chi\otimes V^{\otimes m}$
by the Schur--Weyl argument in Proposition~\ref{act}. Both signs
therefore persist on the
$\chi$-space, contradicting unitarity and simplicity of the image.
There are only finitely many simple modules in the block, so one
choice of $L$ suffices for all the $K$-types used in this argument.
\end{proof}

\subsection{Translation and real parabolic induction}

For a module $X$ of generalized real infinitesimal character $\Lambda$
and an entry $z=\Lambda_j$, let
\[
       \mathcal{T}_zX:=\mathrm{pr}_{\Lambda-e_j}(X\otimes V^{\vee}).
\]
Here $\mathrm{pr}$ denotes projection to the full generalized infinitesimal
character. The multiset $\Lambda-e_j$ depends only on the value $z$.
We set $\mathcal{T}_zX=0$ if $z$ is absent.

\begin{lemma}\label{translate}
Suppose $m\geqslant1$. On restriction to $\mathbb{C}[u_1]\otimes\mathbb{H}_{m-1}$, the generalized
$u_1$-eigenspace of eigenvalue $-L-z$ in $\mathcal{F}_m(X)$ is
$\mathcal{F}_{m-1}(\mathcal{T}_zX)$ as an $\mathbb{H}_{m-1}$-module. All joint polynomial
weights of $\mathcal{F}_m(X)$ are real.
\end{lemma}
\begin{proof}
By Kostant's theorem \cite[Theorem~7.133]{KV}, even for a
generalized infinitesimal character the only possible shifts
are the weights $-e_j$ of $V^{\vee}$.
At $\Lambda$ the trace
Casimir has eigenvalue $\sum_i\Lambda_i^2-\lVert\rho_n\rVert^2$.
Thus $2u_1=C_1-C_0-D$ gives the eigenvalue
$(-2z+1-D)/2=-L-z$ for $u_1$. Different values of $z$ give distinct
eigenvalues, even if some entries repeat. Regrouping $X$ with the first
dual factor replaces $\Omega_{0i}$ by $\Omega_{0i}+P_{1i}$ for $i>1$. This proves the identification. Iteration proves reality.
\end{proof}

We next compare parabolic induction. The general linear factor
will contribute a rectangle with one row for each dimension
of the isotropic space.

Let $P$ stabilize an isotropic $r$-plane, $1\leqslant r\leqslant q$.
Write $I_r(a,b;Y)$ for normalized induction from
$\mathrm{GL}_r(\mathbb C)\times\mathrm U(p-r,q-r)$ of
$(\xi_{a,b}\circ\det)\boxtimes Y$, where $a,b$ are real,
$a+b\in\mathbb Z$ and $Y$ is a Harish-Chandra module.
We abbreviate $I_1(a,b;Y)$ to $I(a,b;Y)$.
The added coordinates are $a+\rho_r$ and $b+\rho_r$, since
the outer blocks of the Levi are $g,\bar g^{-\mathsf t}$
and the differentials on their complexifications are $a,b$
times the trace. Normalized induction preserves the resulting
infinitesimal character \cite[Proposition~2.5.2(i)]{AIMV}.
For a generalized character this assertion about the support
follows by exactness and passage to the simple factors.

Let $\mathbb H^A_d$ be the type $A$ subalgebra on $d$ slots,
including the polynomial variables. Its sign line $\mathrm{st}_d(s)$
has simple reflections $-1$ and successive weights
$s-(d-1)/2,\ldots,s+(d-1)/2$.

\begin{prop}\label{ind}
Put $d=D+a+b$, $s=(a-b)/2$ and $N=rd$. If $d>0$ and $N\leqslant m$,
then
\[
 \mathcal F_m(I_r(a,b;Y))\cong
 \mathbb H_m\otimes_{\mathbb H^A_N\otimes\mathbb H_{m-N}}
      \big(R_{d,r}(s)\boxtimes\mathcal F_{m-N}(Y)\big),
\]
with the same $L$ on the smaller group. Here $R_{d,r}(s)$ is
a simple quotient of the type $A$ induction of the $r$ lines
$\mathrm{st}_d(s+(r+1)/2-i)$ in order $i=1,\ldots,r$.
\end{prop}
\begin{proof}
Take a smooth Fr\'echet globalization of $Y$
\cite[\S6 and Theorem~10.6]{BKr}.
Use an orthonormal decomposition $E_+\oplus V_0\oplus E_-$
for the positive definite metric, with $E_+$ the given
isotropic plane, $E_-=JE_+$ and $J$ diagonal on $V_0$.
In the compact picture the functions with values in $Y\otimes T_m$
satisfy
\[
 f(pg)=\delta_P^{1/2}(p)\sigma(p)f(g),\qquad
 f(gk)=\chi(k)\rho_{T_m}(k)^{-1}f(g),
 \qquad \sigma=(\xi_{a,b}\circ\det)\boxtimes Y.
\]
Evaluation at $1$ identifies the functor space with the
$\chi|_{K\cap P}$-space in $Y\otimes T_m$ since $G=PK$.
On the diagonal $\mathrm U(r)$ of the two outer blocks,
$\chi$ restricts to $\det^{-D}$ and $\sigma$ to $\det^{a+b}$.
Comparing scalar matrices in $\mathrm U(r)$ shows that precisely
$N$ tensor slots must come from the two outer blocks. Choose the
summand
\[
 R\otimes\mathcal F_{m-N}(Y),\qquad
 R=\big((E_-^\vee)^{\otimes N}\big)_{\det^{-d}}.
\]
Its translates, indexed by $W_m/(\mathfrak S_N\times W_{m-N})$,
form a direct sum giving the entire space. Indeed signed
permutations choose the positions of the outer factors and
interchange $E_+^\vee,E_-^\vee$ independently.

Write $e_{ij}$ for ordinary matrix units on the dual basis.
At $1$ the operator $\Omega_{0k}$ acts by
$-\sum_{i,j} e_{ij}^{(k)}dI_r(E_{ij})$. The upper off-diagonal
blocks act by zero. The diagonal blocks give $a+(n-r)/2$ times
the trace, the action of $Y$, and $b-(n-r)/2$ times the trace,
by the block sizes $(r,n-2r,r)$. For a lower block put
$Z_{ij}=E_{ij}+JE_{ij}J$. The second term is upper, so the
right $K$-action gives
\[
 [dI_r(E_{ij})f](1)=
 \left(d\chi(Z_{ij})+\sum_t(Z_{ij}^{\mathsf t})^{(t)}\right)f(1).
\]
Only the $(-,+)$ block can have nonzero $d\chi(Z_{ij})$, and
there $e_{ij}^{(k)}$ kills the chosen summand.

For $k\leqslant N$ a lower block contributes only when $t=k$,
$i$ belongs to $E_-$ and $j$ lies outside it. Summing over the
$n-r$ possible $j$ gives $-(n-r)$.
Combining it with the diagonal term $-b+(n-r)/2$ and \eqref{action}
gives
\[
             u_k=s+(r-d)/2+\sum_{t<k}P_{tk}.
\]
For $k>N$ the middle block contributes the trace tensor for
$\mathfrak{gl}_{n-2r}$. The block $(0,+)$ gives
$-r$ from $t=k$ and the block $(-,0)$ gives
$-\sum_{t\leqslant N}P_{tk}$ by exchanging an outer and a middle
factor. The latter sum cancels the cross terms in \eqref{action}
and the scalar becomes $(n-2r-D)/2$. This gives the smaller
functor action. The coset decomposition and the
Poincar\'e--Birkhoff--Witt basis now give the asserted induction.

It remains to identify $R$. It is irreducible under permutations
by Schur--Weyl duality. Arrange the $N$ slots in $r$ rows of
length $d$, in order. Take an alternating volume tensor in each
column and symmetrize along each row. This gives a nonzero
vector of $R$, as is seen by evaluating row $i$ on the $i$-th
basis vector. For slot $k$ in row $i$, column $v$, the sum of
its flips with any one previous row acts on this vector by $-1$.
Indeed adding the identity gives, up to a scalar, symmetrization
of that row together with $k$. It vanishes since each row
permutation of the column tensor still pairs $k$ with a
slot of that row in an alternating tensor.
Hence $\sum_{t<k}P_{tk}$ acts by $v-i$. Within each row the
simple reflections act by $-1$, proving the quotient description.
\end{proof}

\subsection{Unitarity, induction and Jacquet modules in the Iwahori block}\label{dictionary}

Fix a finite extension $F/\mathbb{Q}_\ell$ with odd residue
cardinality $q_F$.
Put $\nu:=|\cdot|_F$ and $H_m:=\mathrm{SO}_{2m+1}(F)$, split. Induction and
Jacquet functors are normalized for upper standard parabolics.
We write $\times$ for induction on general linear groups and
$\rtimes$ for induction to $H_m$.

Let $I$ be the Iwahori subgroup attached to the upper Borel $B$.
Representations generated by their $I$-invariants form the
Iwahori block. We say the support is \emph{positive real} if each
constituent has supercuspidal support represented by a torus character
$(\nu^{y_1},\ldots,\nu^{y_m})$ with all $y_j\in\mathbb{R}$.
The Weyl group acts by signed permutations, so the multiset
of absolute exponents $|y_j|$ determines this support.

For a finite-length smooth representation $\pi$ of $H_m$, its
\emph{derivative} $D_x[\pi]$ is the coefficient of $\nu^x$ in the class
of the $\mathrm{GL}_1(F)\times H_{m-1}$ Jacquet module, with full multiplicities
\cite[\S2.1]{AM}. For the trivial group $H_0$ put $D_x=0$.
Write $\mathrm{St}_d\nu^s$ for the unitary Steinberg representation
of $\mathrm{GL}_d(F)$ twisted by $\nu^s\circ\det$. Let
$\operatorname{Speh}(d,r)$ be the Speh representation given by the unique
irreducible quotient of the product of
$\mathrm{St}_d\nu^{(r+1)/2-i}$ in order $i=1,\ldots,r$.
Equivalently it is the unique subrepresentation for the
reverse order \cite[\S2.3]{AM}. Thus $\operatorname{Speh}(d,1)=\mathrm{St}_d$.

\Needspace{19\baselineskip}
\begin{lemma}\label{dictionarylemma}
The category of finite-dimensional $\mathbb{H}_m$-modules with real
polynomial weights is equivalent to the category of finite-length
objects of the Iwahori block of $H_m$ with positive real support.
Denote the image
of $\mathcal{F}_m(X)$ under this equivalence by $\Phi(X)$.
\begin{enumerate}[label=(\arabic*),ref=\arabic*]
\item\label{unitary} The equivalence preserves and reflects unitarity of simples.
\item\label{parcomp} Under the hypotheses of Proposition~\ref{ind},
if $\mathcal F_{m-N}(Y)$ has real weights, then
\begin{equation}\label{speh}
        \Phi(I_r(a,b;Y))\cong\operatorname{Speh}(d,r)\nu^s\rtimes\Phi(Y).
\end{equation}
\item\label{rescomp} For $m\geqslant1$, taking the generalized $u_1=-x$ space
corresponds on Grothendieck groups to $D_x$. For $X$ as in Lemma~\ref{translate},
\begin{equation}\label{deriv}
           D_{L+z}[\Phi(X)]=[\Phi(\mathcal{T}_zX)] .
\end{equation}
If $x_j>h$ for every $j$, then $D_x[\Phi(X)]=0$ for $x\leqslant h$.
\end{enumerate}
\end{lemma}
\begin{proof}
We compare the two Hecke actions first, then the Hermitian forms.
We finish with restriction and its left adjoint.

By the Borel--Casselman equivalence, taking $I$-invariants identifies
the Iwahori block with left modules over the affine Hecke algebra
\cite[\S1.3]{BC}. This equivalence preserves and reflects unitarity of
simples \cite[Theorem~1.3.1]{BC}, \cite[Theorem~1.1]{Ci}. Indeed $(I,1)$ is a type and its
algebra, with $\operatorname{vol}(I)=1$, is the crossed product of
the affine Coxeter Hecke algebra by the finite group of length-zero
elements, acting by diagram automorphisms. The involution sends the
basis element of $w$ to that of $w^{-1}$.

We spell out Lusztig's reduction and the comparison of forms of
Barbasch and Moy in our normalization
\cite[\S\S2.5--2.6]{BC}, \cite[Remark~8.5]{Ci}. The positive coroots are
$e_i\pm e_j$ for $i<j$ and $2e_i$, and the parameters are equal.
Write $Q=q_F$, $a_\mu=\mu(\varpi)$ for a uniformizer $\varpi$,
and $T_x=\mathbf 1_{IxI}$. We use the Iwahori--Matsumoto
multiplication rule \cite[Theorems~2.16 and 3.3, Proposition~3.4]{IM}.
For dominant $\mu$ put
$\Theta_\mu=\delta_B^{1/2}(a_\mu)T_{a_\mu}$
and extend multiplicatively to differences of dominant cocharacters.

We verify the convention in the Bernstein relations
\cite[Definition~2.1.1]{BC}. The upper Iwahori has depth zero
on positive roots and one on negative roots. Counting the index
of $I\cap xIx^{-1}$ in $I$ for $x=a_\mu w$ therefore gives
\[
 \ell(a_\mu w)=\sum_{\beta>0}
    \big|\langle\beta,\mu\rangle+\mathbf 1_{w^{-1}\beta<0}\big|,
\]
where $\beta$ runs over roots of the group and $w$ is in the
finite Weyl group. In particular the length is additive for
dominant $\mu$. Each lattice generator $\mu=e_1+\cdots+e_j$
pairs with a simple root in $0$ or $1$. In the first case the
corresponding $T_s$ commutes with $\Theta_\mu$. In the second,
$\ell(sa_\mu)=\ell(a_\mu)-1$ and $(sa_\mu)^2=a_{\mu+s\mu}$
has twice this length, since $\mu+s\mu$ is dominant. Hence
\[
 T_s^{-1}\Theta_\mu T_s^{-1}=Q^{-1}\Theta_{s\mu},\qquad
 T_s\Theta_\mu-\Theta_{s\mu}T_s=(Q-1)\Theta_\mu .
\]
This verifies the relations on generators. The $\Theta_\mu T_w$
are independent by left multiplication by a sufficiently dominant
translation. They span by the relations, since every translation
is conjugate to a dominant one and multiplication by a simple
reflection recovers the adjacent basis element in either length
direction.

With this convention the reduction takes the form
\[
 \Theta_\mu\longmapsto Q^{u(\mu)},\qquad
 T_{s_\alpha}+1\longmapsto(t_{s_\alpha}+1)f_Q(u(\alpha)),\qquad
 f_Q(z):=\frac{Q^{z+1}-1}{z+1}\,\frac{z}{Q^z-1}.
\]
The removable singularities of $f_Q$ at $0,-1$ have positive
limits, and $f_Q$ is positive on the entire real line.
To verify the map, use the polynomial representations induced
from the trivial finite Hecke characters. For $s=s_\alpha$ and
$z=u(\alpha)$ the graded action is $t_s g=sg+(g-sg)/z$.
Thus the proposed $T_s$ acts by
\[
  g\longmapsto Q\,sg+(Q-1)\frac{g-sg}{1-Q^{-z}},
\]
as required by the Bernstein relations.
These representations remain faithful in the completions at the
two corresponding weight orbits. Indeed, over the fraction fields
of the local rings the operators for reduced words are triangular
in the Weyl actions for Bruhat order, with nonzero diagonal.
Distinct Weyl transformations between the same two fields are
linearly independent. Exponentiation identifies the completed
coefficient rings, and the displayed formulas recover each generator
in either algebra. This proves the equivalence on finite-length
modules, including generalized weights, and identifies the standard
Levi subalgebras by the same formulas.

We now let $Q$ vary from $q_F$ down to $1$. In each algebra use
also the auxiliary conjugate-linear anti-involution fixing all the
displayed generators $t_s,u_i$ or $T_s,\Theta_\mu$. The longest
element $w_0=-1$ gives
\[
 u_i^*=t_{w_0}^{-1}u_i t_{w_0},\qquad
 \Theta_\mu^*=T_{w_0}^{-1}\Theta_\mu T_{w_0}.
\]
For the first equality move $u_i$ through a reduced word.
For the second, if $\mu$ is dominant, then
$T_{a_\mu}T_{w_0}=T_{w_0}T_{a_{-\mu}}$ by length additivity
and $T_{a_\mu}^*=T_{a_{-\mu}}$. This fixes the position of the inverse.
Both involutions fix the simple Hecke generators.

Let $B_0$ be the matrix of a nondegenerate Hermitian form invariant
for the auxiliary graded involution, conjugate-linear in the first
variable. Put $C_Q:=\prod_{\alpha>0}f_Q(u(\alpha))$.
Then $B_0 C_Q$ is invariant for the auxiliary affine involution.
Indeed, for a simple $\alpha$, the product with its factor omitted
is $s_\alpha$-invariant and hence commutes with $t_{s_\alpha}$.
This gives
$C_Q(1+t_s)f_Q(z)=f_Q(z)(1+t_s)C_Q$.
The argument reverses since logarithms on the positive spectrum
recover the $u_i$ and every factor is invertible. Thus the
corresponding $*$-invariant forms have matrices
\[
                    B_0 t_{w_0},\qquad B_0 C_Q T_{w_0}.
\]
Conversely, right multiplication by $t_{w_0}^{-1}$ or $T_{w_0}^{-1}$
recovers the corresponding auxiliary form, since each longest
element is self-adjoint for both involutions. The two matrices
have the same inertia. Indeed the second is nondegenerate throughout
and tends to the first as $Q\to1$, since $f_Q\to1$ locally with
all derivatives. This proves~(\ref{unitary}).

For an upper standard parabolic $P=MN$ let
$j:\pi\to r_P\pi$ be the normalized Jacquet projection.
Write $I_R=I\cap R$. We check that $j$ identifies restriction
to the Levi subalgebra with $(r_P\pi)^{I_M}$.
For $a=a_\mu$ dominant, representatives of $IaI/I$ are $bua$,
where $ba$ runs over representatives of $I_MaI_M/I_M$ with
$b\in I_M$ and $u$ over $I_N/aI_Na^{-1}$.
Indeed, in the factorization $I=I_N I_M I_{\bar N}$,
intersection with $aIa^{-1}$ replaces $I_N$ by $aI_Na^{-1}$
and $I_M$ by $I_M\cap aI_Ma^{-1}$, leaving $I_{\bar N}$ unchanged.
The index in $I_N$ is
$\delta_P(a)^{-1}$. Hence for $v\in\pi^I$,
\[
           j(T_a v)=\delta_P(a)^{-1/2}\sum_b r_P(ba)j(v).
\]
Since $\delta_B=\delta_P\delta_{B\cap M}$ on the torus, $j$
intertwines the Bernstein elements. For a finite simple reflection
of $M$ the coset representatives already lie in $M$.

Choose $a$ central in $M$ and strictly contracting $N$.
If $j(v)=0$, averaging $v$ over $a^{-k}I_N a^k$ kills it for
large $k$, since these groups exhaust $N$. The same coset formula
before projection gives $T_{a^k}v=0$, hence $v=0$ by invertibility.
Conversely, lift an $I_M$-fixed vector to an $I_M$-fixed $v$.
For large $k$, $\pi(a^k)v$ is fixed by $I_{\bar N}$ as well.
In the average over $I$ only $I_N$ still acts, leaving the
projection unchanged.
The image of $\pi^I$ is stable under $r_P(a)^{\pm1}$ by the
intertwining just proved, giving surjectivity.

No Jacquet constituent is lost, since all have unramified toral support.
On $\mathrm{GL}_1$ the character $\nu^x$
takes $\varpi$ to $q_F^{-x}$, so $u_1=-x$. Lemma~\ref{translate}
now gives part~(\ref{rescomp}).

For part~(\ref{parcomp}) the direction of induction matters.
Algebraic induction is left adjoint to restriction. By Bernstein's
second adjointness \cite[Theorem~6.3(b)]{BK} it corresponds to
induction from the opposite
parabolic, since
\[
 \operatorname{Hom}_{H_m}(i_{\overline P}\sigma,\pi)
       \cong\operatorname{Hom}_M(\sigma,r_P\pi)
\]
for $P=MN$. Both functors preserve the indicated real loci by Weyl
conjugacy of supercuspidal support. For the type $A$ line
$\mathrm{st}_d(s)$ the same Jacquet calculation gives the
ordered upper Borel exponents $(d-1)/2-s,\ldots,-(d-1)/2-s$.
By Frobenius reciprocity the corresponding irreducible embeds in
this principal series and hence is $\mathrm{St}_d\nu^{-s}$
\cite[\S2.3]{AM}.
Conjugation back to the upper parabolic acts by inverse transpose
on the general linear factor, up to inner automorphisms. It
changes $-s$ to $s$. For $r>1$ apply the same argument inside
$\mathrm{GL}_N$. The reduction and adjunction above apply also
in type $A$, including its central torus. Inverse transpose
takes the opposite block parabolic to the upper one with the
blocks in the same order. The image of $R_{d,r}(s)$ after this
conjugation is therefore a simple quotient of the product of
$\mathrm{St}_d\nu^{s+(r+1)/2-i}$ in increasing order of $i$.
This is exactly the general linear factor of \eqref{speh}.
\end{proof}

\section{A Jacquet module criterion for the image}\label{pairsec}

\subsection{Toral support and the transfer theorem}
We now determine which irreducibles occur in the image of
$\Phi$. The condition on the first Jacquet module will recover
the endpoints of the segments and constrain the signs of the
remaining discrete series.

For $a-b\in\mathbb Z_{\geqslant0}$ let $\Delta[a,b]$ denote the
unique irreducible subrepresentation of
$\nu^a\times\nu^{a-1}\times\cdots\times\nu^b$
\cite[\S2.3]{AM}. We write segments in descending order.
Two segments are \emph{linked} if neither contains the other
and their union is a segment \cite[\S4.1]{Zel}.

We will use M\oe glin's description of \emph{extended cuspidal support}
in the form recalled by Atobe \cite[Definition 2.2 and Proposition 2.3]{AtSet}.
For an \emph{Iwahori-spherical} representation, that is, one with nonzero
$I$-fixed vectors, this support consists of the torus characters in
the supercuspidal support together with their duals. If the representation
belongs to an Arthur packet, the diagonal restriction of the parameter
gives the same multiset. Each summand $\rho\boxtimes S_a$ contributes
\[
              \rho\nu^{(a-1)/2},\ \rho\nu^{(a-3)/2},\
                         \ldots,\ \rho\nu^{-(a-1)/2}.
\]
Here $\rho$ denotes a bounded irreducible Weil representation, identified with a unitary
supercuspidal representation by the local Langlands correspondence.
In particular this rule applies to tempered parameters.

A real infinitesimal character $\Lambda$ of $\mathrm U(p,q)$
can be partitioned into $q$ pairs of integral sum and $h$ distinct
entries in $(n-1)/2+\mathbb Z$. Indeed, the minimal Levi is
$\mathrm{GL}_1(\mathbb C)^q\times\mathrm U(h)$. Apply Casselman's
subrepresentation theorem \cite[Theorem~4.4]{BKr}. Taking a composition
series of the finite-dimensional inducing module reduces the claim
to the character calculation for $I(a,b;Y)$, since $n-h=2q$. Conversely, the same principal
series realizes every such choice. Choose $L$ so that $x_j>h+1$ for all
$j$. Set
\begin{equation}\label{support}
 E_h:=\{1/2,3/2,\ldots,h-1/2\},\quad
 \mathcal X:=E_h\sqcup\{x_1,\ldots,x_n\},\quad
 M(\Lambda):=\bigsqcup_{y\in\mathcal X} M_y .
\end{equation}
For $y\geqslant0$, $M_y$ has one entry at each positive $y-j$ for
$j\in\mathbb Z_{\geqslant0}$. If $y$ is integral, zero also occurs
with multiplicity $1/2$.
Here $E_0=\varnothing$. The \emph{small endpoints} are the
elements of $E_h$ and the \emph{large endpoints} are the $x_j$. For $c,d>0$ with $c+d$
integral, $M_c\sqcup M_d$ consists of the absolute values in
$[c,-d]$. Each unpaired $x_j$ is a nonintegral half-integer.
Thus $M(\Lambda)$ is an ordinary multiset of size $m$.

\Needspace{10\baselineskip}
\begin{thm}[Transfer]\label{transfer}
At any fixed real infinitesimal character of $\mathrm U(p,q)$
with $p\geqslant q$, for sufficiently large $L$, $\Phi$ gives a
bijection from simple modules onto the irreducible
Iwahori-spherical representations of $H_m$ of positive real
support satisfying
\begin{equation}\label{target}
       \text{multiset of absolute exponents } M(\Lambda),\qquad
       D_x[\Pi]=0\quad(x\leqslant h).
\end{equation}
This bijection restricts to a bijection of the unitary subsets.
\end{thm}

The derivative condition follows for every image from
Lemma~\ref{dictionarylemma}. For the support, the odd difference
polynomial in Lemma~\ref{telescoping} satisfies
\[
 P_k(c+1/2)+P_k(d+1/2)=\sum_{t\in[c,-d]}t^{2k}.
\]
For $y\in\tfrac12+\mathbb Z_{\geqslant0}$ we have
$P_k(y+1/2)=\sum_{t\in M_y}t^{2k}$. Here $t^0=1$ also at zero. Thus \eqref{zformula} gives
the even power sums of $M(\Lambda)$, which determine the
multiset of absolute exponents by Lemma~\ref{dictionarylemma}.

\Needspace{18\baselineskip}
\subsection{The endpoints of the Langlands segments}

\begin{lemma}[Endpoint pairs]\label{pairs}
Let $\Pi$ be an irreducible Iwahori-spherical representation
of positive real support satisfying \eqref{target}. Its Langlands embedding is
\[
    \Pi\ \hookrightarrow\
    \Delta[c_1,-d_1]\times\cdots\times\Delta[c_f,-d_f]\rtimes\tau,
      \qquad h<c_j<d_j ,
\]
where $\tau$ is tempered with parameter $\bigoplus_k S_{2e_k+1}$,
$e_k>0$. With multiplicities,
\begin{equation}\label{pairsrel}
 \mathcal X= \bigsqcup\nolimits_j\{c_j,d_j\}\sqcup\{e_k\}_k.
\end{equation}
Remove equal pairs from the parameter of $\tau$. Write $\tau$ as a summand
of the induction of the corresponding $\mathrm{St}_{2e+1}$ with a discrete
series $\tau_0$ for the remaining parameter. Then $\tau_0$ is Iwahori-spherical,
with sign $(-1)^j$ at the $j$th smallest endpoint for $1\leqslant j\leqslant h$.
\end{lemma}

\begin{proof}
Use the submodule convention in \cite[\S2.4]{AM}.
By uniqueness of supercuspidal support, $\tau$ has unramified
toral support and all the general linear segments consist of
real powers of $\nu$. Thus $c_j+d_j$ is integral and the extended
support of $\tau$ forces all bounded Weil factors to be trivial.
For the moment a summand $S_{2e_k+1}$ may have $e_k=0$.

We first show that every $c_j$ exceeds $h$. The centers $(c_j-d_j)/2$ of the general linear factors are negative
and in nondecreasing order. If $f>0$, choose $j$ minimizing $c_j$.
For $i<j$ we have $c_i\geqslant c_j$ and
$c_i-d_i\leqslant c_j-d_j$, so $d_i\geqslant d_j$. Thus a preceding segment contains the $j$-th segment when
$c_i-c_j$ is integral. Otherwise the two segments are unlinked,
since their exponents lie in distinct cosets of $\mathbb Z$.
The two products of an unlinked pair are irreducible and have
the same composition factors \cite[Theorems~1.9 and~9.7(a)]{Zel}.
We can therefore move the chosen factor to the front.
Embedding this factor into its defining
principal series gives an embedding of $\Pi$ into
$\nu^{c_j}\rtimes\sigma$ for a finite-length $\sigma$. Normalized
Frobenius reciprocity for the upper parabolic gives
$D_{c_j}[\Pi]\ne0$. By \eqref{target} we get $c_j>h$, and minimality gives
$h<c_i<d_i$ for all $i$.

Each segment contributes $M_{c_i}\sqcup M_{d_i}$, and each
tempered summand contributes $M_{e_k}$. In a union of such
strings the number of endpoints at $t\geqslant0$ is the multiplicity
at $t$ minus that at $t+1$, with the multiplicity of zero
doubled before differencing. This proves \eqref{pairsrel},
including the exclusion of $e_k=0$.

The asserted deletion follows from tempered induction
\cite[Theorem~3.3(4)]{AJ}. All remaining lengths are even,
since an odd-dimensional summand in a symplectic parameter has
even multiplicity. They are distinct, hence the remaining
parameter is discrete. Uniqueness of supercuspidal support again
gives the assertion about Iwahori vectors. No small endpoint was
removed. If the first sign on $E_h$ were positive or two
consecutive signs there were equal, Xu's embeddings
\cite[Proposition~8.1(2),(3)]{Xu} would embed $\tau_0$ into an
induction with first factor $\nu^{1/2}$ or
$\Delta[y+1,-y]$ for $y,y+1\in E_h$. This factor commutes past
every preceding segment. Those with endpoints in $1/2+\mathbb Z$
contain it, and the others are unlinked with it. Frobenius
reciprocity would contradict \eqref{target}.
\end{proof}

\subsection{Discrete series and their signs}\label{discrete}
Let
$\phi=\bigoplus_{i=1}^k S_{2y_i+1}$ with $0<y_1<\cdots<y_k$
nonintegral half-integers, and write $\varepsilon_i$ for the signs of the
discrete series label. For the split odd orthogonal group the label is
a character of the elementary abelian component group modulo the
diagonal central element, hence a word of signs of product one. Distinct
members of the packet have distinct words \cite[\S2.4]{AM}.
We use Arthur's Whittaker normalization for these labels
\cite[Theorem~2.2]{Xu}. The split odd orthogonal group is adjoint,
so there is a single conjugacy class of Whittaker data.
\begin{lemma}\label{defect}
If $\pi(\phi,\varepsilon)$ has Iwahori vectors, then
\[
          \sum_{i=1}^k(-1)^{i-1}\varepsilon_i=
          \begin{cases}0&k\text{ even},\\1&k\text{ odd}.\end{cases}
\]
If $\varepsilon_i=\varepsilon_{i+1}$, then $D_{y_{i+1}}[\pi(\phi,\varepsilon)]\ne0$.
\end{lemma}
\begin{proof}
Induct on $\sum_i(y_i+1/2)$ starting at the empty parameter.
For an adjacent equal pair, Xu's embedding \cite[Proposition 8.1(2)]{Xu}
places
$\pi(\phi,\varepsilon)$ in $\Delta[y_{i+1},-y_i]\rtimes\pi'$ with that
pair deleted in $\pi'$. This gives the derivative assertion by
Frobenius reciprocity. Deletion preserves unramified toral support and
the alternating sum. If no adjacent signs agree and $y_i>y_{i-1}+1$, with $y_0=-1/2$,
we may lower $y_i$ by one without changing its sign
\cite[Lemma~7.3(1)]{Xu}. If there is no gap and $\varepsilon_1=+1$,
the first entry can be deleted by \cite[Proposition~8.1(3)]{Xu}. The old sum is then one minus the new sum. In each case
the smaller representation still has toral support by uniqueness of
supercuspidal support. In the only remaining nonempty case there are no
gaps, signs alternate and the least sign is negative. The representation
is supercuspidal by M\oe glin's criterion \cite[Theorem 7.4]{Xu}.
This is impossible in the Iwahori block of a group of positive rank.
\end{proof}

Let $T$ consist of $n$ distinct entries in
$(h-1)/2+\mathbb Z$. Harish-Chandra's classification
\cite[Theorem~11.178]{KV} labels the
$\binom np$ discrete series at $T$ by a word with $p$ plus
and $q$ minus signs. The plus signs mark entries of the first
compact factor. We read entries in increasing order.

\Needspace{15\baselineskip}
\begin{prop}\label{count}
Fix $h\geqslant0$ and a finite set $S\subset(h-1)/2+\mathbb Z$.
For sufficiently large $L$ and every subset $T\subseteq S$ of
size $n=h+2q$, $q\geqslant0$, the functor $\Phi$ gives a bijection
of these discrete series of $\mathrm U(h+q,q)$ with the
Iwahori-spherical discrete series of parameter
\[
      \bigoplus_{y\in E_h\sqcup (L+T)} S_{2y+1}
\]
whose signs on $E_h$ alternate starting with minus. If
$z_1<\cdots<z_n$ are the entries of $T$ and $\delta_i$ are
the real signs, the packet signs are
\begin{equation}\label{orientation}
       \varepsilon(L+z_i)=(-1)^{h+i-1}\delta_i .
\end{equation}
\end{prop}

\begin{proof}
Enlarge $S$ to an interval in its lattice. All characters
involved still form a finite list, so choose $L$ simultaneously for them in Proposition~\ref{separation} and
for the required bounds on $x_j$.

Induct on $q$. Apply Lemma~\ref{pairs} to the image $\Pi$ of a
real discrete series. All endpoints are distinct, so $\tau$ is
discrete with the required signs on $E_h$. Its parameter has
$2(h+q-f)$ summands. In Lemma~\ref{defect} the small endpoints
contribute $-h$ to the alternating sum, so at least $h$ other
summands remain. Thus $f\leqslant q$. If $f>0$, the induction hypothesis
realizes $\tau$ as the image of a real discrete series. Use that
discrete series and the characters
$\xi_{c_j-L,d_j-L}$ in the indicated order to form a real
induction. Its character is $T$ by \eqref{pairsrel}, and it maps
to the inducing module with negative exponents in Lemma~\ref{pairs}, since
\[
      D+(c_j-L)+(d_j-L)=c_j+d_j+1 .
\]
For tied exponents first group the characters in a complex
general linear group. After removing the common real twist take
an irreducible tempered summand. The distinct twists are negative
and in increasing order. Thus the real induction has a
nontempered irreducible submodule by the submodule form of the
Langlands classification \cite[Theorem~11.198 and Remarks~4--5]{KV}.
Its image must be $\Pi$, the unique simple submodule of the
target standard module. This contradicts separation from the original discrete
series. Thus $f=0$. For $q=0$ the bound $f\leqslant q$ already
gives this conclusion.

The words $((-1)^{i-1}\varepsilon_i)_{i=1}^{2p}$ of
Lemma~\ref{defect} have $p$ signs of each kind. The small
endpoints use $h$ minus signs, leaving $p$ plus and $q$ minus
signs. There are only $\binom np$ such words. All occur, since
the images are distinct.

We next identify the word attached to each discrete series. If $z_i-z_{i-1}>1$ for $i>1$,
lower $z_i$ one step. The operator $\mathcal T_{z_i}$ takes
the discrete series to the discrete series with the same word.
Indeed, realize it by good-range induction from a compact Cartan.
Only this entry can be lowered in the tensor identity
\eqref{euler}, and the result is still in the same open chamber.
On the other side $D_{L+z_i}$ lowers the corresponding endpoint
with its sign unchanged, by \cite[Lemma~7.3(1)]{Xu}.
By \eqref{deriv} we may thus close all gaps.

For consecutive entries $z,z+1$ of the same real sign,
$\mathcal T_{z+1}$ is zero. Indeed, \eqref{euler} again retains
just one term. Its parameter is weakly dominant, with the
two equal entries on a simple compact wall. Weak dominance
identifies the left and right middle-degree modules, and the
compact wall forces the latter to vanish
\cite[(5.106)--(5.107) and Proposition~11.180]{KV}.
It follows from \eqref{deriv} and
Lemma~\ref{defect} that the two packet signs are opposite.
At a fixed pair the number of words with equal signs is
$\binom{n-2}{p-2}+\binom{n-2}{p}$, with out-of-range terms
zero. This is the same for real words and for adjusted packet
words. Since the correspondence is bijective, equality of
adjacent real signs is equivalent to equality of the adjusted signs. The two words coincide up to
simultaneous reversal of signs. When $p>q$ the sign counts exclude a reversal. For $n=0$
there is nothing to prove.

Suppose $p=q>0$ and $\delta_1=-1$. Lower the smallest endpoint
$L+z_1$ to $1/2$ and then try to lower it once more. Up to
$1/2$ the packet signs do not change by \cite[Lemma~7.3(1)]{Xu}.
The real translations stay in the open chamber throughout.
After the last translation the least real entry is $-L-1/2$
on the second compact factor. The tensor space now vanishes.
Indeed for any occurring $K$-type of highest weight $\mu$,
some coordinate of $\mu+\rho_c$ on that factor is at most
$-L-1/2-p/2$ by the discrete series Blattner formula
\cite[(5.108a)]{KV} (also \eqref{blattner} for singleton intervals).
The least entry has noncompact half-sum $-p/2$ and every
noncompact positive root has nonpositive coefficient there.
Thus the least coordinate of $\mu$ on this factor is at most
$-L-1$. But $\chi^{-1}$ times this $K$-type must be polynomial to
occur in the tensor construction, and $a_-=L$.
Throughout this descent the tensor degree
$\sum_i(L+z_i+1/2)$ stays positive, since the other entries
are fixed. Thus \eqref{deriv} still applies even when
Proposition~\ref{separation} need no longer apply at the new character. Hence $D_{1/2}$ vanishes, which forces
$\varepsilon(L+z_1)=-1$ by \cite[Lemma~7.3(3)]{Xu}.
The bijection of words gives the other first sign as well.
This proves \eqref{orientation}.
\end{proof}

\subsection{Surjectivity on irreducibles}

\begin{proof}[Proof of Theorem~\ref{transfer}]
Only surjectivity remains by Proposition~\ref{separation} and
Lemma~\ref{dictionarylemma}. For $\Pi$ satisfying \eqref{target}
apply Lemma~\ref{pairs}. The discrete parameter of $\tau_0$ has
$h$ small endpoints and $h+2q'$ large ones, where $q'$ is $q$
minus the number of removed pairs, including those producing the
general linear factors of the Langlands embedding. In particular
the total number of endpoints of $\tau_0$ is even. The small
endpoints contribute $-h$ to the alternating sum of
Lemma~\ref{defect}, so there must be at least $h$ large endpoints.
Thus $q'\geqslant0$. The remaining large endpoints are distinct
nonintegral half-integers. By
Proposition~\ref{count} this discrete series comes from a real
discrete series on the corresponding entries $e-L$. Use
$I(e-L,e-L;\cdot)$ for each tempered pair and
$I(c_j-L,d_j-L;\cdot)$ for each Langlands segment. By exactness
of parabolic induction and Lemma~\ref{dictionarylemma}, $\Pi$ is
a composition factor of the image of the resulting real induction.
Every simple constituent of the real induction has simple
image by Proposition~\ref{separation}. One of them therefore
maps to $\Pi$. There are only finitely many subsets and pairings of
the original entries involved, so $L$ can be chosen in advance.
\end{proof}

\begin{cor}\label{llc}
Under the hypotheses of Theorem~\ref{transfer} write
$\phi_X|_{\mathbb C^\times}=\bigoplus_{(a,b)}\xi_{a,b}$ in the
standard representation, with multiplicities. The Langlands
parameter of the image is
\begin{equation}\label{liftL}
    \phi_{\Phi(X)}
      =\bigoplus_{j=1}^h S_{2j}\ \oplus\
       \bigoplus_{(a,b)}\nu^{(a-b)/2}\boxtimes S_{D+a+b}.
\end{equation}
\end{cor}
\begin{proof}
For discrete series the assertion follows from
\cite[Theorem~2.1(3)--(4)]{AtTheta} and Proposition~\ref{count}.
A tempered $X$ is a summand of an induction from a discrete
series and unitary characters of $\mathrm{GL}_1(\mathbb C)$
\cite[p.~913]{KV}. Indeed these are the cuspidal Levi factors
for $\mathrm U(p,q)$. At real infinitesimal character each such
character is $\xi_{a,a}$. It adds two copies of itself to the
restricted parameter by \cite[Theorem~2.1(5)]{AtTheta} and gives
$\mathrm{St}_{D+2a}$ by
\eqref{speh}. Thus \eqref{liftL} follows for tempered $X$ from
\cite[Theorem~3.3(4)]{AJ}.

In general, write $X$ as the Langlands quotient of the induction
from a tempered representation and characters $\xi_{a,b}$ with
$a>b$ in decreasing order of $a-b$
\cite[Theorem~11.198]{KV}. In the standard representation
of the dual group the two outer blocks contribute $\xi_{a,b}$
and its conjugate inverse $\xi_{b,a}$ to the restricted
parameter. For a repeated exponent one
may first induce the corresponding unitary characters on a
complex general linear group after removing the common twist.
The tempered principal series is semisimple, and we may
take the required tempered factor as a quotient.
By exactness and \eqref{speh}, $\Phi(X)$ is a simple
quotient of the corresponding standard module with the
same ordered positive exponents $(a-b)/2$. This proves the
formula by
\cite[Theorem~3.3(5)]{AJ}.
\end{proof}

For $p=q$, $F=\mathbb Q_\ell$ and $\Lambda$ satisfying
\eqref{lattice}, the formula for the underlying parameter
coincides with the map $\iota$ of Deng, Huang, Xu and Zhao
\cite[(1.3) and the following display]{DHXZ}. Indeed $D$ is
odd, and in their notation $\delta=D$, $2t_i=a+b$ and
$s_i=(a-b)/2$. The calculation above requires no comparison
of their parametrizations of component group characters.

\section{Transfer of Arthur packets and the integral unitary dual}\label{sec:descent}

\subsection{The lift of a packet}\label{recover}

Fix $p\geqslant q$ and a real infinitesimal character $\Lambda$ of $G$.
For an Arthur parameter $\psi$ at $\Lambda$, with summands
$(t_i,b_i)$ as in \eqref{eq:interval}, set
\begin{equation}\label{packetlift}
  \psi^{L}:=\bigoplus_{j=1}^{h}S_{2j}\boxtimes S_1\ \oplus\
             \bigoplus_i S_{D+t_i}\boxtimes S_{b_i}.
\end{equation}
The Weil action is trivial. For large $L$ this is a parameter for $H_m$.
Indeed its dimension is $2m$ by \eqref{m}, and $D+t_i+b_i$
is odd precisely for a good-parity summand. The other summands
occur with even multiplicity. This lift agrees with
\eqref{liftL} on tempered parameters.
Call a representation \emph{of Arthur type} if
it occurs in an Arthur packet.

\begin{thm}[Packet comparison]\label{compare}
At every fixed real infinitesimal character and for all sufficiently
large $L$, a simple $X$ is of Arthur type if and only if $\Phi(X)$
is of Arthur type. More precisely, for each $\psi$ as above,
\begin{equation}\label{packetimage}
       \Phi\big(\Pi_\psi(p,q)\big)=
       \{\Pi\in\Pi_{\psi^{L}}:\Pi^I\ne0,\quad
                  \Pi\text{ satisfies }\eqref{target}\}.
\end{equation}
\end{thm}

There are two assertions to prove in the reverse direction.
For a prescribed $\psi$, a member of $\Pi_{\psi^L}$ in the image
must come from $\Pi_\psi(p,q)$. For an arbitrary packet meeting
the image, we must also produce a parameter of the form
\eqref{packetlift} for the given member. This may require changing
packets. We first treat \eqref{lattice}. Parabolic induction then
accounts for the summands of bad parity.

\subsection{Positive endpoints in good parity}

Assume \eqref{lattice} through Corollary~\ref{labels}.
We use Atobe's \emph{extended multisegments} for Arthur parameters of good parity
\cite[Definition 3.1 and \S3.2]{At}. When the Weil group acts trivially,
this means that each summand $S_{a_i}\boxtimes S_{b_i}$ has $a_i+b_i$ odd.
For $a_i,b_i$ positive integers put
\[
       A_i:=(a_i+b_i)/2-1,\qquad B_i:=(a_i-b_i)/2 .
\]
Thus $b_i=A_i-B_i+1$. We write the interval $[B_i,A_i]$ in
increasing order and retain Atobe's descending notation for the row
$[A_i,B_i]$ in $\mathcal{E}=([A_i,B_i],l_i,\eta_i)_i$. The labels satisfy
\[
  l_i\in\mathbb{Z},\qquad 0\leqslant l_i\leqslant\lfloor b_i/2\rfloor,\qquad
  \eta_i\in\{\pm1\},\qquad
  \prod_i(-1)^{\lfloor b_i/2\rfloor+l_i}\eta_i^{b_i}=1 .
\]
The sign is immaterial if $2l_i=b_i$. We list rows from greatest to
least. An \emph{admissible order} places $i$ before $j$ whenever
$A_i>A_j$ and $B_i>B_j$. If some $B_i$ is negative, the
construction of $\pi(\mathcal{E})$ also requires $(P')$, which places $i$
before $j$ whenever $B_i>B_j$.

\Needspace{12\baselineskip}
\begin{lemma}[Positive endpoints]\label{positive}
Every Iwahori-spherical $\Pi$ of Arthur type satisfying
\eqref{target} occurs as
$\pi(\mathcal E)$ with trivial Weil action and
\begin{equation}\label{endpoints}
                        B_i>0,\qquad
                  \bigsqcup_i[B_i,A_i]=\mathcal X .
\end{equation}
For such a packet we may prescribe any admissible order, changing
the labels if necessary.
\end{lemma}
\begin{proof}
All points of $M(\Lambda)$ are nonintegral half-integers.
By the support formula \cite[Proposition~2.3]{AtSet}
all bounded Weil factors are trivial and every diagonal
$\mathrm{SL}_2$ summand has even dimension. Thus each
$a_i+b_i$ is odd. By \cite[Theorem~3.4]{At} we may write
$\Pi=\pi(\mathcal E)$, using an order satisfying $(P')$.

Apply Atobe's Algorithm~5.6 with $\rho$ the trivial character
\cite[pp.~40--41]{At}. It preserves $\Pi$ but may change the
packet. If the least lower endpoint $B$ of the resulting rows
is negative, the assertion following the algorithm gives the
hypotheses of \cite[Theorem~5.1(2)]{At}. In particular the rows
with $B_i=B$ have $l_i\geqslant1$ and the representation obtained
by shortening them is nonzero. Thus a succession of derivatives
of $\Pi$ is nonzero in the Grothendieck group. The exponents,
in order of application, are
the entries of the segments $[B,-A_i]$ for these rows, taken
together in decreasing order. The first is $B$, contradicting
\eqref{target}. Since all endpoints are nonintegral half-integers,
they are positive.

Clebsch--Gordan gives $\bigoplus_{y=B_i}^{A_i} S_{2y+1}$
on the diagonal for row $i$. Differencing the multiplicities at
$y$ and $y+1$ in \eqref{support} proves \eqref{endpoints}.
The same packet formula now applies in every admissible order.
\end{proof}

\subsection{Separating the intervals}\label{separate}

We recall M\oe glin's construction in Atobe's notation
\cite[\S\S2.2, 3.2 and Theorem~2.7]{At}. The same formulas appear in the account of
Atobe and M\'inguez \cite[\S3.5]{AM}. When the positive intervals are disjoint
and in decreasing order, $\pi(\mathcal{E})$ is the Langlands quotient with
general linear factors
\begin{equation}\label{glsegments}
 \mathrm{St}_{A_i+B_i+1}\nu^{(b_i-1)/2-j},
             \qquad 0\leqslant j<l_i ,
\end{equation}
arranged by nonincreasing exponent, and discrete series part
\begin{equation}\label{trim}
   \phi=\bigoplus_i\ \bigoplus_{y=B_i+l_i}^{A_i-l_i} S_{2y+1},
       \qquad\varepsilon_{B_i+l_i+k}=(-1)^k\eta_i
       \quad(0\leqslant k<b_i-2l_i).
\end{equation}
Thus for the discrete series we remove $l_i$ entries at each end
of row $i$. An empty interval contributes nothing. To obtain these data, embed
each Speh factor in Atobe's socle formula into the induction of its
columns
$\Delta[B_i+j,-A_i+j]$ with centers $-(b_i-1)/2+j$.
Columns from distinct rows are nested because the original intervals
are disjoint. They commute under induction by Zelevinsky's theorem
\cite[Theorems~1.9 and~9.7(a)]{Zel}.
Within a row their centers are already increasing. Sorting gives an
embedding into the induced module with negative exponents in
nondecreasing order. As members of Arthur
packets are unitary \cite[\S2.4]{AM}, Hermitian duality gives
\eqref{glsegments}. This agrees with the calculation of Deng, Huang,
Xu and Zhao \cite[Theorem 3.5]{DHXZ}.

When the intervals overlap, choose nonnegative integers $r_i$ with
$[B_i+r_i,A_i+r_i]$ separated in the prescribed order. This changes
$a_i$ by $2r_i$ and keeps $b_i$ and the sign condition fixed.
Retain the labels to get
$\mathcal{E}^\sharp$ for $H_{m+\sum_i b_ir_i}$. Starting with $\pi(\mathcal{E}^\sharp)$, take the rows
from last to first. At row $i$, for $k=r_i,r_i-1,\ldots,1$, apply
the following ordinary derivatives from left to right
\begin{equation}\label{lower}
             D_{B_i+k},\ D_{B_i+k+1},\ \ldots,\ D_{A_i+k}.
\end{equation}
The result is $[\pi(\mathcal{E})]$ in the Grothendieck group.
Here we use the defining construction in \cite[\S3.2]{At},
which gives equality with multiplicity one when the result is
nonzero. Atobe numbers the rows from least to greatest, so his first
row is our last. The factors act from right to left. In the notation of
\cite[p.~10]{At},
$D_{\nu^y,\ldots,\nu^x}=D_x\circ\cdots\circ D_y$ for $y\leqslant x$.
Thus \eqref{lower} uses ordinary first derivatives, with no factorial.

If $\pi(\mathcal{E})$ has Iwahori vectors, so does $\pi(\mathcal{E}^\sharp)$.
Indeed a Jacquet constituent has the same total supercuspidal support,
up to Weyl conjugacy, as the original irreducible representation.
The extra factors in \eqref{lower} are unramified characters. The
entire support is therefore unramified toral, and the same reasoning
applies to the residual discrete series in \eqref{trim} for the
shifted intervals.

\begin{lemma}\label{small}
Suppose \eqref{endpoints} holds and $\Pi=\pi(\mathcal E)$
satisfies \eqref{target}. Keep the rows in $E_h$ fixed and
separate the remaining rows as above. Each row in $E_h$ has $l_i=0$,
and the signs on $E_h$ in the separated discrete parameter
alternate starting with minus. The rows in $E_h$ may be replaced
by singletons with these signs, without changing $\Pi$.
\end{lemma}
\begin{proof}
There is a gap between small and large endpoints, so no row
meets both. The rows in $E_h$ are already disjoint.
Write $z_1,\ldots,z_N$ for the exponents in \eqref{lower},
in order of application. All are greater than $h+1$.
By transitivity, the simultaneous generalized eigenspace for
the ordered characters $\nu^{z_1},\ldots,\nu^{z_N}$ of the
$\mathrm{GL}_1^N$ factor of the Jacquet module has residual
class $[\Pi]$. It has length one and, as a primary summand,
is a quotient. Frobenius reciprocity gives
\[
       \pi(\mathcal E^\sharp)\ \hookrightarrow\
                    \nu^{z_1}\times\cdots\times\nu^{z_N}\rtimes\Pi .
\]
Hence $D_x[\pi(\mathcal E^\sharp)]=0$ for $0<x\leqslant h$.
Indeed, Tadi\'c's formula \cite[Theorem~2.8 and Corollary~2.9]{AJ}
allows only the exponents $\pm z_j$ or a contribution from $D_x[\Pi]$.

Now use the embedding of $\pi(\mathcal E^\sharp)$ into the
induction of the columns in Section~\ref{separate}.
If $l_i>0$ for some row in $E_h$, its first column is
$\Delta[B_i,-A_i]$. We can put this column first in the entire
induction, since columns of other rows commute with it by containment.
This gives a nonzero derivative at $B_i$, a contradiction.
With no such columns, the argument at the end of
Lemma~\ref{pairs} forces the asserted signs on $E_h$.
Splitting these rows into singletons does not change
the separated Langlands data or the subsequent derivatives.
\end{proof}

\subsection{Translation of a whole interval}\label{wall}
We now explain how to lower an entire interval one unit at a time,
even when some of its entries also occur in other intervals.
Use the Euler classes $\mathcal A$ of Section~\ref{sec:real}.
We give a direct proof of the following case of the translation formula
of Deng, Huang, Xu and Zhao \cite[Proposition 3.9]{DHXZ}.

\Needspace{10\baselineskip}
\begin{lemma}\label{shift}
Let the intervals $I_i=[v_i,w_i]$ of \eqref{chain} have weakly
decreasing centers. Choose nonnegative
integers $r_i$ so that the $I_i+r_i$ are disjoint in decreasing order. Starting
at $\mathcal{A}(I_1+r_1,\ldots,I_s+r_s)$, take rows from last to first.
For row $i$ and $k=r_i,\ldots,1$ apply, from left to right,
\begin{equation}\label{trpath}
                   \mathcal{T}_{v_i+k},\ \mathcal{T}_{v_i+k+1},\ldots,\ \mathcal{T}_{w_i+k}.
\end{equation}
The result is $\mathcal{A}(I_1,\ldots,I_s)$ in the Grothendieck group.
\end{lemma}
\begin{proof}
Consider a single pass on the current interval $[v,w]=I_i+k$, of length
$b$. All earlier rows have bottom $>w$. Every later row has center
strictly below $(v+w)/2$, since $k\geqslant1$ and those rows have already
reached their destinations.

Since $G$ is connected, the infinitesimal character of each Levi
term in \eqref{euler} shifts by $\rho(\mathfrak u)$ under induction
\cite[Corollary~5.25(a)]{KV}. At each step we keep the terms
with the prescribed shifted character. Within each block
the dual Pieri rule subtracts one from a highest-weight coordinate
whenever dominance is preserved, with multiplicity one.
Indeed, dualize and twist by a determinant power so that the last
coordinate is zero. Apply the one-box rule
\cite[Corollary~9.2.4]{GW} and undo the twist and duality.
Thus a path over $b$ steps subtracts amounts $d_{j,1}\leqslant\cdots\leqslant d_{j,b_j}$,
all nonnegative, from the entries of row $j$ listed from top to bottom.
In particular, every affected row loses at least one unit at its bottom.

Record the value of each entry just before it decreases.
The prescribed projections force this list to be $v,v+1,\ldots,w$,
since lowering two different values gives different multisets.
No earlier row can participate, since its first decrement
would already lie above $w$. A later row reaching at least $w$
has bottom strictly below $v$ by the center inequality. Lowering
its bottom would violate the prescribed projections. Hence the decrement at $w$ must come from
the top of the current row. The Pieri inequalities then force all $b$ entries of this row to
decrease at least once, exhausting the $b$ steps. The unique Pieri path to this determinant twist runs from
bottom to top. It has coefficient one and exactly the prescribed
intermediate characters. Iteration proves the formula, even across
singular characters.
\end{proof}

\subsection{Comparison in good parity and the component group}

\begin{proof}[Proof of Theorem~\ref{compare} under \eqref{lattice}]
We first choose the shifts independently of $L$. There are only
finitely many decompositions of $\Lambda$ into intervals with
weakly decreasing centers. For each, choose nonnegative integer
shifts $r_i$ separating the intervals in the given order.
Apply Proposition~\ref{count} to the union of all shifted entries.
Now choose one $L$ large enough for this application and for
Proposition~\ref{separation} at the finitely many characters along
these paths, including $\Lambda$.

Start with an image representation $\Pi$ of Arthur type.
Use Lemma~\ref{positive} and order the rows above $h$ by decreasing
center with ties broken by decreasing length. This order is
admissible. The corresponding intervals $I_i=[B_i-L,A_i-L]$ decompose
$\Lambda$ and give real parameters $t_i=A_i+B_i-2L$ and
$b_i=A_i-B_i+1$. Apply the prescribed shifts $r_i$ to the
rows above $h$. By Lemma~\ref{small} we can take the rows in $E_h$
to be singleton rows. This puts $\Pi$ in the packet for
\eqref{packetlift}. If we start with a member of the right side
of \eqref{packetimage}, choose its labels in this same order
for the given $\psi^L$ and use these same shifts.

The discrete parameter \eqref{trim} of the separated rows has
Iwahori vectors and the required signs on $E_h$. Its number of large
endpoints is $n-2\sum_i l_i\geqslant h$, by the sign count in
Lemma~\ref{defect}. Proposition~\ref{count} gives a real discrete
series at the corresponding entries $y-L$. By \eqref{orientation} the alternating signs on each interval
remaining above $h$ in \eqref{trim} give constant real signs there.
Take those $b_i-2l_i$ signs together with $l_i$ signs of each
kind for the signature $(p_i,q_i)$ of the block. The totals are
$p,q$, with $\min(p_i,q_i)=l_i$ even when the interval
in \eqref{trim} is empty.

Let $X^\sharp$ be the good-range module for these signatures
and the shifted intervals. Its Langlands quotient data are the
real discrete series just obtained and the characters $\xi_{a,b}$
for
\[
           a=A_i-L+r_i-j,\qquad b=B_i-L+r_i+j,\qquad 0\leqslant j<l_i .
\]
Indeed the maximally split Cartan in each block pairs the
outermost entries and leaves the unpaired entries on the
larger side. The separation of the shifted intervals gives
strict positivity on $\Delta(\mathfrak u)$, so the Langlands
quotient calculation of \cite[Corollary~11.219]{KV} applies, as
made explicit in
\cite[Theorem~3.4 and Appendix~B.4--B.5]{DHXZ}.
As $D+a+b=A_i+B_i+2r_i+1$ and $(a-b)/2=(b_i-1)/2-j$,
Lemma~\ref{dictionarylemma} identifies the image of the standard
module with the standard module of \eqref{glsegments} for the
shifted rows. Exactness and simplicity give
$\Phi(X^\sharp)\cong\pi(\mathcal E^\sharp)$ by uniqueness of
the irreducible quotient. Now \eqref{deriv} identifies
\eqref{trpath} with \eqref{lower}. Lemma~\ref{shift} gives
\begin{equation}\label{descent}
          [\Phi(A_{\mathfrak q}(\lambda))]=
             [\pi(\mathcal E)]=[\Pi]
\end{equation}
for the original intervals. This proves one inclusion in
\eqref{packetimage} and, by injectivity on simples,
reflection of Arthur type.

Conversely begin with any nonzero real packet member in the
specified order. Separate its rows, and use the same good-range
calculation for $X^\sharp$, setting $l_i=\min(p_i,q_i)$.
The real discrete series left after removing $l_i$ entries at
each end of each row has constant signs on each remaining interval.
By \eqref{orientation} its image has alternating signs on those
intervals and the prescribed signs on $E_h$.
Use the first sign in increasing order on each nonempty interval
in \eqref{trim} as $\eta_i$. This gives valid labels, since their sign
condition is exactly product one on the discrete parameter.
Indeed the product on such an interval is
$(-1)^{\lfloor b_i/2\rfloor-l_i}\eta_i^{b_i}$.
Comparing the standard modules and descending as in
\eqref{descent} gives $[\Phi(X)]=[\pi(\mathcal E)]$ for the
original packet member $X$. The left side is nonzero by detection. Thus
$\pi(\mathcal E)$ is nonzero and belongs to the prescribed packet.
Theorem~\ref{transfer} gives \eqref{target}.
\end{proof}

\Needspace{12\baselineskip}
\begin{cor}\label{labels}
Under \eqref{lattice}, let
$\widetilde g_i$ correspond to the summand
$S_{D+t_i}\boxtimes S_{b_i}$ and let $g'_j$ correspond to
$S_{2j}\boxtimes S_1$. Then for $X\in\Pi_\psi(p,q)$,
\begin{equation}\label{comparison-signs}
 \langle\widetilde g_i,\Phi(X)\rangle_{\psi^L}
          =(-1)^{b_i}\epsilon_X(g_i),\qquad
 \langle g'_j,\Phi(X)\rangle_{\psi^L}=(-1)^j .
\end{equation}
\end{cor}
\begin{proof}
Set $\delta_i=\operatorname{sgn}(p_i-q_i)$ when $p_i\ne q_i$ and
$\delta_i=1$ otherwise. After separation, the entries of $E_h$ and
those left in rows $k>i$ in \eqref{trim} precede the entries
of row $i$ in increasing order. Hence \eqref{orientation} gives
\[
 l_i=\min(p_i,q_i),\qquad
 \eta_i=(-1)^{h+\sum_{k>i}b_k}\delta_i .
\]
If $2l_i=b_i$, either choice of $\eta_i$ gives the same label.

Apply Atobe's character formula \cite[Theorem~3.6]{At} with
the corrected definition \cite[Definition~A.1]{AtSet}
(see also \cite[Definition~5.2(ii)(b)]{XuPacket}). A pair can contribute
to the correction set $Z(\psi^L)_i$ only if the earlier row has
strictly smaller $a$. Here the $a_i=D+t_i$ decrease weakly,
followed by $2h,2h-2,\ldots,2$. Hence every correction set is
empty and the character on row $i$ is
$(-1)^{\lfloor b_i/2\rfloor+l_i}\eta_i^{b_i}$.

Now $(-1)^{l_i}\delta_i^{b_i}=(-1)^{q_i}$,
$\lfloor b_i/2\rfloor\equiv\binom{b_i}{2}\pmod2$, and
$h+n$ is even. Comparison with \eqref{realcharacter} gives
the first identity. The signs on $E_h$ give the second.
\end{proof}

For $p=q$ one can also see the factor $(-1)^{b_i}$ directly on
the real side. Exchanging the two compact factors replaces
$q_i$ by $p_i$ in \eqref{realcharacter}, changing the sign by
$(-1)^{p_i-q_i}=(-1)^{b_i}$.

\subsection{Removing the summands of bad parity}\label{sec:integer}

\begin{proof}[Completion of the proof of Theorem~\ref{compare}]
Suppose $\Pi$ lies both in the image of Theorem~\ref{transfer}
and in an Arthur packet. Fix such a packet.
Extended cuspidal support forces all bounded Weil factors
of the parameter to be trivial. In particular all the entries of $M(\Lambda)$ are in
$\frac12\mathbb Z$. Write $S_a\boxtimes S_b$ for its parameter
summands. Those with $a+b$ even occur in pairs. By M\oe glin's packet formula
\cite[Theorem~2.5]{At}, we have an
irreducible induction
\[
             \Pi=\Big(\mathop{\times}_{(a,b)}\operatorname{Speh}(a,b)\Big)
                       \rtimes\Pi_0,
\]
with one factor for each such pair, where $\Pi_0$ is in the
packet of the remaining good-parity summands. All factors
are Iwahori-spherical by supercuspidal support.

Each pair must have $B=(a-b)/2>h$. Indeed put $A=(a+b)/2-1$.
The unitary Speh factors can be taken in any order
\cite[\S2.3]{AM}. Place the
chosen one first and use its subrepresentation realization
\[
     \operatorname{Speh}(a,b)\ \lhook\joinrel\longrightarrow\
             \Delta[B,-A]\times\cdots\times\Delta[A,-B].
\]
Expanding the first segment, we see that $D_B[\Pi]\ne0$
by Frobenius reciprocity. This proves the inequality by
\eqref{target}.

On the diagonal these two copies contribute two occurrences
of each endpoint $B,B+1,\ldots,A$. These account for
\emph{all} the integer endpoints of $\mathcal X$, because the
remaining summands contribute only nonintegral half-integers.
Here, as in Lemma~\ref{positive}, we recover endpoints by
differencing the support multiplicities at $y,y+1$ for $y>0$.
Each copy therefore gives the real interval
$[B-L,A-L]=I(a-D,b)$ of bad parity. Remove these copies and
write $\Lambda_0$ for the remaining real entries. With
$r=\sum_{(a,b)}b$ over the halved list, we have $r\leqslant q$.
Indeed the minimal principal series supplies $h$ distinct
large nonintegral half-integer endpoints, which all remain.
Each of the original $q$ pairs has integral sum, so either
both endpoints are integral or both are nonintegral
half-integers. We have removed precisely the former pairs.
Hence $\Lambda_0$ is an infinitesimal character for
$\mathrm U(p-r,q-r)$ satisfying its weight lattice condition.

After removing these strings the multiset of absolute
exponents for $\Pi_0$ is $M(\Lambda_0)$. The derivative vanishing in
\eqref{target} also passes to $\Pi_0$.
Indeed, for the full induction above, Tadi\'c's formula
\cite[Theorem~2.8]{AJ} includes the term obtained by taking the derivative on $\Pi_0$
and inducing with all the general linear factors unchanged.
This term is nonzero if the derivative is nonzero, and all
multiplicities are nonnegative. The degree decreases by $\sum_{(a,b)}ab$, as follows
from \eqref{m} since each removed pair has $2b$ entries of mean
$(a-D)/2$. Thus $\Pi_0$ satisfies \eqref{target} at $\Lambda_0$
with the same $h$ and $L$. By the good-parity case
$\Pi_0=\Phi(X_0)$ for a real packet member $X_0$.
The rank-zero case uses the identity functor. Now \eqref{speh}
with $t=a-D$ identifies the induction of $\chi_t\circ\det$ on
$\mathrm{GL}_b(\mathbb C)$ with induction by $\operatorname{Speh}(a,b)$.
The packet formula of Section~\ref{sec:real} thus gives a real
Arthur preimage of $\Pi$. By Theorem~\ref{transfer} this preimage
is unique.

If the initial parameter is $\psi^L$, the removed pairs are
exactly the lifts of the bad-parity pairs of $\psi$. The residual
parameter is $\psi_0^L$, so the good-parity comparison gives
$X_0\in\Pi_{\psi_0}(p-r,q-r)$. Conversely every member of
$\Pi_\psi(p,q)$ maps into $\Pi_{\psi^L}$ by the same two
induction formulas and \eqref{speh}. This proves
\eqref{packetimage}. There are only finitely many submultisets
of $\Lambda$ to consider in choosing $L$.
\end{proof}

\Needspace{16\baselineskip}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $X$ be irreducible unitary with integral coordinate differences.
We may take $p\geqslant q$, since exchanging the two compact
factors exchanges the two signatures in each inducing block and
leaves the intervals unchanged.
By Theorem~\ref{transfer}, $\Pi=\Phi(X)$ is unitary.
Under \eqref{lattice}, each pair in \eqref{liftL} satisfies $a-b\in\mathbb Z$,
so $D+a+b+|a-b|=D+2\max(a,b)\in 2\mathbb Z$.
The small summands $S_{2j}$ are also even-dimensional.
Thus the Langlands parameter of $\Pi$ has good parity. It follows
that $\Pi$ is of Arthur type by Atobe and M\'inguez
\cite[\S2.4 and Theorem~1.1]{AM}.

Otherwise $p=q$ and the supercuspidal support consists entirely
of characters $\nu^k$ with $k\in\mathbb Z$. This is
\emph{purely bad parity} in Lo's terminology,
since the reducibility point of the trivial character for
$H_1\cong\mathrm{PGL}_2(F)$ is $1/2$. Indeed, at this exponent
the principal series pulls back to $\nu^{1/2}\times\nu^{-1/2}$
on $\mathrm{GL}_2(F)$, with trivial quotient. Again $\Pi$ is of Arthur
type by \cite[Definition~1.1 and Theorem~1.2]{Lo}. The exception
there concerns symplectic groups only.

In fact the multiplicity test in \cite[p.~2, (a)--(b)]{Lo} becomes
exactly \eqref{eq:matrix}. Here $h=0$, so for $D+i+j>0$
the multiplicity of $\nu^{(i-j)/2}\boxtimes S_{D+i+j}$ in
\eqref{liftL} is $m_{ij}$. Adding one to a negative exponent
at fixed dimension replaces $(i,j)$ by
$(i+1,j-1)$. For $j=i+1$ the two multiplicities agree by symmetry.

Theorem~\ref{compare} puts $X$ in an Arthur packet. The converse
and the two descriptions follow from Section~\ref{sec:real},
including uniqueness in bad parity by Lemma~\ref{lem:matrix}.
\end{proof}

\section{Dirac cohomology and the absence of cancellation}\label{numerator}

We prove the multiplicity and parity assertions of Theorem~\ref{formula}
for $A=A_{\mathfrak q}(\lambda)$ in the mediocre range, including $A=0$.
This argument is independent of the transfer theorem.

Let $S=S^+\oplus S^-$ be the spin module. Here $D$ denotes the
Dirac operator on $A\otimes S$. By unitarity it is self-adjoint
on each isotypic subspace, so $H_D(A)=\ker D/(\ker D\cap\operatorname{im}D)=\ker D^2$.
On the $E_\gamma$-isotypic subspace, Parthasarathy's formula gives
$D^2=\|\gamma+\rho_c\|^2-\|\Lambda\|^2$ for the trace form
\cite[(1) and (3)]{BDW}. Indeed, the central terms cancel, and the
trace form on the derived algebra is a positive multiple of the
Killing form. When $A\ne0$, \eqref{hp-identity} shows that
only $\gamma=\xi-\rho_c$ can contribute, with $\xi=(P\mid Q)$ a
rearrangement of $\Lambda$ strictly decreasing in each part.
For every such $\xi$ the entire isotypic subspace contributes.

\subsection{Multiplicity in the full spin tensor product}

Use variables $X_i$ for the $p_i$ plus positions and $Y_i$ for the
$q_i$ minus positions of block $i$. The two colors of the variables
refer to these two signs. Let $X,Y$ be the concatenated lists, $T_i:=(X_i,Y_i)$, and set
\[
   \Delta(T):=\prod_{a<b}(t_a-t_b),\qquad
   U_{P,X}:=(x^{-h})_{h\in P,\,x\in X},\qquad
   R(z):=\frac{1+z}{1-z}.
\]
Rows of $U_{P,X}$ are in decreasing order of $h$. Write
\begin{equation}\label{local}
 B_i(T_i):=\left(\prod_{t\in T_i}t^{v_i}\right)
       \Delta(X_i)\Delta(Y_i)\prod_{x\in X_i,\,y\in Y_i}(x+y).
\end{equation}
Up to a monomial and a sign, this is $\Delta(X_i,-Y_i)$.
Its monomials assign $I_i$ bijectively to the block, with coefficient
the product of the two sorting signs within the colors. Indeed the
decreasing assignment with larger entries in $X_i$ has sign $+1$.
All assignments decreasing within each color follow by interchanging
consecutive exponents of opposite colors. Each exchange changes both
the Vandermonde sign and the sign from the negative variables.

\Needspace{14\baselineskip}
\begin{prop}\label{ct}
Write $\operatorname{CT}$ for the constant term in all the variables.
With $C:=\prod_i p_i!q_i!$ we have
\begin{equation}\label{full}
 [A\otimes S:E_{\xi-\rho_c}]=
 \frac1C\operatorname{CT}
 \Bigl[\det U_{P,X}\det U_{Q,Y}
        \prod_i B_i(T_i)\prod_{u\to t} R(t/u)\Bigr].
\end{equation}
The product runs over pairs of opposite colors in different
blocks, with $u$ in the later block. Expand each factor using $R(z)=1+2\sum_{a\geqslant1}z^a$. A common translation of
the intervals and $\xi$ leaves the coefficient unchanged.
\end{prop}
\begin{proof}
Use the positive roots for the order $T_1,T_2,\ldots$ and denote by
$\rho_{uc}$ and $\rho_{un}$ the compact and noncompact half-sums in
$\mathfrak u$. Let $\delta_K$ and $\delta_{K\cap L_{\mathfrak q}}$ be the compact
Weyl denominators, with leading exponent the respective compact
half-sum, and $\operatorname{Alt}_K$ the unnormalized alternating sum
over the compact Weyl group. We first derive the Blattner formula
in our normalization,
\begin{equation}\label{blattner}
 \delta_K\operatorname{ch}A=
 \frac{1}{C}\operatorname{Alt}_K
  \left(\delta_{K\cap L_{\mathfrak q}}\,
        e^{\lambda+\rho_{uc}+2\rho_{un}}
        \prod_{\beta\in\Delta(\mathfrak u\cap\mathfrak p)}
               (1-e^\beta)^{-1}\right).
\end{equation}
Put $M=K\cap L_{\mathfrak q}$, $\mathfrak u_c=\mathfrak u\cap\mathfrak k$,
$\mathfrak u_n=\mathfrak u\cap\mathfrak p$ and $r=\dim\mathfrak u_c$.
Write $\Lambda_{-1}W=\sum_j(-1)^j\bigwedge^j W$ and
$N=\mathbb C_{\lambda+2\rho_{un}}\otimes\operatorname{Sym}\mathfrak u_n$.
Apply the Euler characteristic formula of Knapp and Vogan
\cite[Theorem~5.64]{KV} to the inducing character, which is
admissible with scalar central action. Concentration in degree $r$
comes from \cite[Theorem~3.1(b)]{Trapa}. Thus the multiplicity of
a $K$-type $V$ in $A$ is
\[
 (-1)^r\left\langle N\otimes\det(\mathfrak u_c),\,
        V\otimes\Lambda_{-1}\mathfrak u_c\right\rangle_M
   =\left\langle N,\,V\otimes\Lambda_{-1}\mathfrak u_c^\vee\right\rangle_M .
\]
Indeed the determinant comes from the twist by
$\bigwedge^{\mathrm{top}}\mathfrak u$, and the first exterior
sum is the Euler factor of the cochains for
$\overline{\mathfrak u}\cap\mathfrak k$.
Multiplying the character of
$V\otimes\Lambda_{-1}\mathfrak u_c^\vee$ by $\delta_M$
gives $e^{-\rho_{uc}}\delta_K\operatorname{ch}V$.
For $V$ of highest weight $\mu$, compact Weyl orthogonality on
$M$ therefore gives
\[
 \frac1{|W(M)|}\operatorname{CT}\!
 \left(e^{\rho_{uc}}\delta_M\operatorname{ch}N\,
                   \operatorname{Alt}_K e^{-\mu-\rho_c}\right).
\]
Moving the alternation to the first factor gives the coefficient
of $e^{\mu+\rho_c}$ in \eqref{blattner}, with $C=|W(M)|$.

The spin character is compact Weyl invariant, so it can be multiplied
inside the alternation. The roots in $\mathfrak u\cap\mathfrak p$
supply $e^{-\rho_{un}}\prod_\beta(1+e^\beta)$. The remaining shift
$\lambda+\rho_{uc}+\rho_{un}$ has value $(v_i+w_i)/2$ on block $i$.
Combining this shift, the compact denominator of the block and the
internal spin factors gives exactly \eqref{local}. Extracting the
coefficient of $e^\xi$ in the alternating numerator now gives
\eqref{full} by the Weyl character formula.

All extractions are finite. Each positive exponent $a$ from $R(t/u)$
transfers $a$ units from a later block to an earlier one. Across
any cut between blocks the total transfer is fixed by the change
of the sum on the initial blocks. This bounds every exponent for
each term of the two determinants.
\end{proof}

\subsection{Parity of a Dirac constituent}

We use the exterior algebra of the noncompact root spaces
from plus to minus, twisted by the negative of their half-sum,
and grade it by exterior degree. This fixes $S^+$ and $S^-$. Reversing one root in the polarization
changes the supercharacter by a sign. For a sign assignment giving $\xi$,
let $\tau$ be the permutation taking the concatenated, decreasing
intervals to $P$ followed by $Q$, distinguishing equal entries by
their assigned signs.

\begin{lemma}\label{parity}
The coefficient of $E_{\xi-\rho_c}$ in $\operatorname{DI}(A)$ is zero
if no such assignment exists. Otherwise it is
\begin{equation}\label{sign}
           (-1)^{\sum_i p_iq_i}\operatorname{sgn}(\tau)\,m(\xi).
\end{equation}
In particular the sign is independent of the assignment giving $\xi$.
Reversing the grading reverses all signs.
\end{lemma}
\begin{proof}
The supercharacter gives the index since $D$ pairs the two parities
off its kernel. In \eqref{blattner} the cross factors cancel and the
internal factors $x+y$ become $y-x$. Reordering the polarization
by blocks gives the sign $(-1)^{\sum_{i<j}q_i p_j}$. Replacing
$y-x$ by $x-y$ gives $(-1)^{\sum_i p_iq_i}$ and leaves the ordinary
Vandermonde on each block. Thus each assignment contributes its internal
shuffle signs and the two compact sorting signs. Together with the
polarization sign these are precisely $\operatorname{sgn}(\tau)$.
Permutations within each color of each block account for $C$.

Join two blocks by an edge when they share entries. The resulting
simple graph is a forest, since the existence of the target
$\xi$ bounds each multiplicity by two. In a cycle, an interval with smallest upper
endpoint would share that endpoint with both neighbors, contradicting
the multiplicity bound. For a fixed $\xi$ the signs of the entries
occurring once are prescribed. The number of shared entries marked
plus at either endpoint of each edge is determined by successively
removing leaves. Thus two assignments giving $\xi$ differ by
exchanging the signs of the two copies of an even number of
values on each edge. Each exchange is
one transposition in $\tau$. This proves \eqref{sign}.
\end{proof}

Consequently, if an assignment giving $\xi$ exists, then
\begin{equation}\label{binomial}
          m(\xi)=\prod_{i<j}\binom{|I_i\cap I_j|}{a_{ij}},
\end{equation}
where $a_{ij}$ counts the shared entries marked plus in block $i$.
This recovers the index multiplicity of \cite[Theorem~5.11]{DW}.
To prove Theorem~\ref{formula} it remains to bound \eqref{full}
from above.

We evaluate \eqref{full} by two operations. First we interchange
adjacent intervals, one contained in the other. Then we cut the
list at a level across which no transfer is possible. The only
computation left is for two equal intervals. We use the same
residue calculation for the interchange and for the equal case.
Throughout, $\xi$ rearranges the given entries into two strictly
decreasing rows of the prescribed sizes. In particular no entry
occurs three times. After a cut each smaller list and its target
may be translated together to the weight lattice for the new rank,
by Proposition~\ref{ct}.

\Needspace{12\baselineskip}
\subsection{Interchanging nested intervals}

\begin{lemma}\label{swap}
For adjacent intervals $I\subsetneq J$, both \eqref{full}
and $m(\xi)$ are invariant under the change of order
\[
 \begin{array}{ccccc}
      I & J && J & I\\
      (a,b)&(c,d)&\longleftrightarrow &(p'-b,q'-a)&(b,a),
 \end{array}
 \qquad p'=a+c,\quad q'=b+d.
\]
Use zero for any list with a negative signature entry.
\end{lemma}
\begin{proof}
The two copies of each value in $I$ must have opposite signs.
Reverse these signs and interchange the intervals. This gives
the required bijection, including the obstruction if a signature
would become negative.

For the coefficient identity we allow $I=J$ as well.
Put $m=|I|$ and $N=|J|$. Translate all entries, including
the target, so that $I=[k,k+m-1]$ and $J=[0,N-1]$.
Thus all exponents are integral and $0\leqslant k\leqslant N-m$.
The change of signatures for proper containment agrees with
\cite[(2.3)]{CH}. Let $X,Y$ be the combined
variables of the two colors in the pair, of sizes $p',q'$,
and put $Z=X\sqcup Y$. For $S\subset Z$ of size $m$, put
\[
 F_S=\Delta(X)\Delta(Y)\prod_{x\in X,y\in Y}(x+y)
      \frac{\prod_{z\in S}z^k}{\prod_{z\in S,w\notin S}(z-w)}.
\]
Only opposite colors can give poles away from zero.

For $U\subseteq Y$ define $L_U(s,t)$ by integrating
\[
       \sum_{|S|=m}s^{|S\cap X|}t^{|S\cap Y|}F_S H
            \prod_{z\in Z}\frac{dz}{2\pi i z},
\]
term by term over positively oriented circles about zero.
Here $H$ is a fixed Laurent polynomial.
Give the $x$'s distinct radii between $2$ and $3$. In each
term give radius $1$ to $U\cap S$ and radius $4$ to the
remaining $y$'s. Define $R_U(s,t)$ by giving radius $1$
instead to $U\setminus S$.

For $U=Y$, the two prescriptions expand selected variables
respectively below and above unselected variables of the other
color. Thus the two local contributions to \eqref{full} are
\[
 \frac{(-1)^{a q'+b p'}}{p'!q'!}[s^at^b]L_Y(s,t),\qquad
 \frac{(-1)^{a q'+b p'+m}}{p'!q'!}[s^bt^a]R_Y(s,t).
\]
Here $H$ includes the two target determinants. The factors
involving outside blocks are symmetric in each combined color,
since the two blocks are adjacent. Take constant terms in
the outside variables, including these factors in $H$.
Only finitely many terms matter by the cut bounds in
Proposition~\ref{ct}, applied at the boundaries of the pair
and to the remaining blocks. The resulting $H$ is alternating
in each color. We may therefore alternate the local factors
and divide by $p'!q'!$. The internal permutations cancel the
four block factorials, leaving the choice of $S$. In the first order
each opposite-color cross factor has denominator $w-z$ with
$z\in S$, giving $ad+bc$ minus signs. In the second order
the reversed same-color differences give
$b(p'-b)+a(q'-a)$ minus signs.

The key identities, valid for every Laurent polynomial $H$, are
\begin{equation}\label{contour}
          L_U(s,t)=R_U(-t,-s),\qquad
          L_U(1,1)=0\quad\text{if } |U|<m .
\end{equation}
Extracting coefficients in the first identity proves the lemma.
For $m=0$ both assertions are immediate. Suppose $m>0$.
When $U$ is empty, all terms use the same contours. The polynomial $\sum_S F_S\prod_{z\in S}t_z$
is invariant under simultaneous translation of the $t_z$.
Indeed in its derivative in the all-ones direction the coefficient
indexed by $A$ of size $m-1$ is a common factor times
\[
 \sum_{z\notin A}
 \frac{z^k\prod_{v\in A}(v-z)}
      {\prod_{w\notin A\cup\{z\}}(z-w)}=0
\]
by interpolation at $N+1$ points, since $k+m-1<N$.
Putting $t_z=s$ on $X$ and $t_z=t$ on $Y$ gives a multiple
of $(s-t)^m$, proving both claims for $U=\varnothing$.

We now induct on $m$. Assume both assertions for $m-1,N-1$.
To add $y_j\notin U$, shrink its circle in the indicated terms.
On the left a pole at $y_j=x_i$ is crossed when $y_j$ is selected
and $x_i$ is not. Number the variables of each color starting
at one. Write $L_U^{ij},R_U^{ij}$ for the smaller integrals with
$x_i,y_j$ deleted, $m,N$ each decreased by one, and test polynomial
\[
 H_{ij}=\operatorname{CT}_{x_i}
 \left(2x_i^k H|_{y_j=x_i}\!
       \prod_{z\in Z\setminus\{x_i,y_j\}}(x_i+z)\right).
\]
The change on the left is
\[
 L_{U\cup\{y_j\}}(s,t)-L_U(s,t)
     =t\sum_i(-1)^{i+j+m}L_U^{ij}(s,t).
\]
Indeed, extracting the two variables from their Vandermondes
gives $(-1)^{i+j-2}$. The remaining differences cancel against
the denominator, reversing $m-1$ of them for the selected variables.
The measure $dy_j/y_j$ cancels the $x_i$ in $2x_i$, and shrinking
the circle subtracts the residue. This gives the displayed sign.

On the right of \eqref{contour} the change has the same formula
with $R_U^{ij}(-t,-s)$ in place of $L_U^{ij}(s,t)$. Now $x_i$
is selected and $y_j$ is not. The weight $-t$ compensates for
the denominator $x_i-y_j$ in place of $y_j-x_i$.
Since $H_{ij}$ is Laurent and independent of the remaining
selection, and $k\leqslant (N-1)-(m-1)$, the first identity
follows by induction. For the second, if $|U|+1<m$, each
residue vanishes at $s=t=1$ since $|U|<m-1$. This proves
\eqref{contour}.
\end{proof}

\subsection{Cutting the list}

Fix a threshold $a$ and split the entries into those at least $a$
and those below $a$. Suppose the rows entirely in the first part
come first and those entirely in the second come last, with at
most one row meeting both parts. Split $\xi$ at the same threshold.
This determines the signature of each piece of the divided row.
For example, the number of plus signs on the piece at or above
$a$ is the number of entries of $P$ at least $a$ minus the
plus counts of all preceding rows.

\begin{lemma}\label{cut}
Each of \eqref{full} and $m(\xi)$ is the product of its values
on the two parts. Both vanish if the prescribed counts are
inconsistent.
\end{lemma}
\begin{proof}
Signs can be assigned independently on the two parts, since
both copies of a doubled value stay on the same side. For the coefficient, expand each $B_i$ and
use symmetry to take decreasing initial exponents in each color of
each block. Their coefficient is one and the omitted permutations
cancel $C$.

Consider the positions whose initial exponents are at least $a$.
No exponent can be transferred out of this set, since it includes
all rows preceding any of its positions. Its initial sum is already
the largest possible sum for that many positions in $\xi$. Thus
nothing enters the set either, and the final exponents there are
exactly the entries at least $a$. In either color these positions
come first, so the target determinants split with no sign. The sorted assignments
in a split row are precisely the concatenations of the two sorted
assignments. All factors joining the two sides contribute their
constant terms. No combinatorial factor remains, since the
ordered assignments have already absorbed the factorials in
both smaller constant terms.
\end{proof}

\subsection{Two equal intervals}

\begin{lemma}\label{equal}
For two copies of $[0,m-1]$ the value of \eqref{full} is
$\binom{m}{r}$, where $r$ is the plus count of the first row.
\end{lemma}
\begin{proof}
Necessarily $P=Q=[0,m-1]$ and the signatures are
$(r,m-r),(m-r,r)$. After a common translation to the weight
lattice, Lemma~\ref{parity} gives the lower bound $\binom mr$.
The differences between the full multiplicities and these
bounds are nonnegative for every $r$. Since the bounds add to
$2^m$, it suffices to prove the same sum for the full multiplicities.

Take $N=m$, $k=0$ and $H=\Delta(X^{-1})\Delta(Y^{-1})$
in the calculation of Lemma~\ref{swap}. Since $p'=q'=m$,
the sum is $(-1)^m L_Y(1,1)/(m!)^2$. Shrink the $m$ circles
in a fixed order. By \eqref{contour} the integral vanishes
until the last circle shrinks. In every smaller integral obtained
by taking a residue we can repeat this argument, since
\eqref{contour} holds for arbitrary Laurent polynomials. Thus only complete
matchings of $Y$ with $X$ contribute. Each shrinking gives
a minus sign and every $y$ must be selected, so only $S=Y$
enters the iterated residues.

For any of the $m!$ bijections $\sigma:Y\to X$, set
$y=\sigma(y)$ after multiplying $F_Y H$ by
$\prod_{y\in Y}(1-\sigma(y)/y)$. The result is
\[
       2^m\prod_{i<j}(1-x_i^2/x_j^2)(1-x_j^2/x_i^2)
          =2^m\Delta(X^2)\Delta(X^{-2}).
\]
Indeed each diagonal factor supplies $2$, and the two
Vandermondes in $Y$ acquire the same permutation sign.
The constant term is $2^m m!$. The two factorials and the
sign therefore cancel, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{formula}]
It suffices to show that \eqref{full} equals
$m(\xi)$. Indeed, if $m^+$ and $m^-$ are the two graded multiplicities,
\eqref{full} is $m^++m^-$ and Lemma~\ref{parity} gives
$|m^+-m^-|=m(\xi)$. Equality forces one of $m^+,m^-$ to vanish.

First sort the upper endpoints in weakly decreasing order by
interchanging adjacent inverted pairs. For this sorting we use only the two numerical expressions,
without assuming that a new list is still in the mediocre range.
Each inverted pair in the original order is nested,
by the mediocre condition. Every pair interchanged in this sorting
was inverted in that order. Lemma~\ref{swap} applies, and if a resulting
signature has a negative entry, both sides vanish.

Induct on the number of entries for lists with ordered upper
endpoints. One interval gives one by \eqref{local}. If $v_1$ is
not the smallest entry, cut at $v_1$. For $i>1$ the sets $I_i\cap[v_1,\infty)$
lie in $I_1$ and are pairwise disjoint, since no entry occurs
three times. A row meeting both sides contains $v_1$, so its
upper endpoint is the last one at least $v_1$.
Lemma~\ref{cut} gives two smaller lists with ordered upper endpoints.

Otherwise $I_1$ contains every other interval, so these are mutually
disjoint. If $w_1>w_2$, cut at $w_2+1$. If $w_1=w_2$ and
$v_1<v_2$, interchange the first two rows by Lemma~\ref{swap}
and cut at $v_2$. Both cuts again give smaller lists. Finally, if
$I_1=I_2$, there is no third row, and after translation
Lemma~\ref{equal} gives exactly the number of sign assignments.

For an arbitrary irreducible unitary $X$, apply
Corollary~\ref{dirac} when $H_D(X)\ne0$. The formula just proved
excludes every common constituent of the two parities. Thus
$H_D(X)\ne0$ if and only if $\operatorname{DI}(X)\ne0$,
which is equivalent to ellipticity by
\cite[Theorem~8.3]{Huang2015}. A compact Cartan is fundamental.
\end{proof}

\section{Dirac cohomology in Arthur packets}\label{classsec}

\subsection{Multiplicity and the component group}\label{sec:across}

Keep the grading of Section~\ref{numerator} and fix a good-parity
Arthur parameter $\psi$ at $\Lambda$. Recall that
$\mathcal R_{p,q}(\Lambda)$ consists of the rearrangements
$\xi=(P\mid Q)$ of $\Lambda$ in two strictly decreasing rows of
lengths $p$ and $q$. If there are none, every packet member has
zero Dirac cohomology. We assume henceforth that
$\mathcal R_{p,q}(\Lambda)$ is nonempty. In the forest of Lemma~\ref{parity} the vertices
$V$ index the intervals in the order of Section~\ref{sec:real}. Give each edge in
$E$ weight $m_e=|I_i\cap I_j|$ for $e=ij$. Thus $d=\sum_e m_e$ is
the number of doubled values.

Use the characters $\epsilon_X$ of \eqref{realcharacter}.
Write $\alpha_{ij}(a):=a_i a_j$ for $a\in\{\pm1\}^V$, and let
$[\nu]$ denote a shift of parity by $\nu\in\mathbb Z/2$.

\Needspace{15\baselineskip}
\begin{thm}[Graded form of Theorem~\ref{total}]\label{eqpacket}
Fix $\xi\in\mathcal R_{p,q}(\Lambda)$. Put the plus sign at the
earlier occurrence of every doubled value and give the single
values the signs prescribed by $\xi$. Let $X_0$ be the resulting packet
member and $\nu_0$ the parity in \eqref{sign}. Then
\begin{align}
 &\bigoplus_{X\in\Pi_\psi(p,q)}\epsilon_X\otimes
  \operatorname{Hom}_{\widetilde K}(E_{\xi-\rho_c},H_D(X))
 \nonumber\\
 &\hspace{18mm}\cong
 \epsilon_{X_0}[\nu_0]\otimes
 \bigotimes_{e=ij\in E}
     \big(\mathbf1\oplus\alpha_{ij}[1+b_i+b_j]\big)^{\otimes m_e}.
 \label{component}
\end{align}
Exactly $2^{|E|}$ distinct component group characters occur.
Each occurs in just one parity with multiplicity $2^{d-|E|}$.
The number of distinct representations contributing to this
weight is $\prod_{e\in E}(1+m_e)$.
\end{thm}

\begin{proof}
For each doubled value choose which copy receives the plus sign.
These choices determine the signature of every interval.
By Theorem~\ref{formula} the corresponding module is nonzero.
Distinct signatures in this order give distinct representations
by \cite[Theorem~4.1]{MR}. Conversely, every copy of the prescribed
type is counted once by this procedure.

Exchanging the two signs at one doubled value on $ij$ multiplies
the component group character by $\alpha_{ij}$, by
\eqref{realcharacter}. Thus $\alpha_{ij}$ itself descends to the
component group, being the quotient of two characters that do.
For coincident intervals the two row generators have the same
image, and $\alpha_{ij}$ takes the value $-1$ on each. The
exchange is one transposition in $\tau$, and it
changes $p_iq_i+p_jq_j$ by $b_i+b_j$ modulo two. This proves
\eqref{component}. Forgetting the grading and component group
gives the direct sum in Theorem~\ref{total}. The edge characters are independent, since
every nonempty subforest with an edge has a leaf. Prescribing
the parity of the number of exchanges on each edge therefore
specifies the character and the grade, leaving $2^{d-|E|}$
choices. Prescribing the actual numbers of exchanges specifies
the signature and conversely, by leaf removal as in
Lemma~\ref{parity}.
\end{proof}

For an individual representation the multiplicity of this type
is at most $\binom{d}{\lfloor d/2\rfloor}$. Indeed
\eqref{binomial} counts subsets of the doubled values with fixed
cardinality on each edge, hence with fixed total cardinality.
For $d\geqslant1$ two identical intervals of length $d$ in
$\mathrm U(d,d)$ attain the bound when $\lfloor d/2\rfloor$ positions in the first
interval are marked plus. For $d=0$ every occurring type has
multiplicity one.

\paragraph{Growing multiplicity.}
For $\mathrm{U}(2r,2r)$, $r\geqslant2$, take $r$ blocks of signature
$(2,2)$, with intervals of length four whose upper endpoints are
$3/2,3/2-2,\ldots,3/2-2(r-1)$. Only successive intervals meet,
in two entries each. Assign one of the two single values at each
end to $P$ and the other to $Q$. On each intersection exactly one
entry must be plus in the earlier block. Hence each of these four
choices of $(P,Q)$ gives a constituent of multiplicity $2^{r-1}$.
The two remaining choices put both single values at one end in $P$.
Each gives multiplicity one.

High multiplicities of genuine $\widetilde K$-types in Dirac
cohomology already occur in the special unipotent representations
of $\mathrm U(p,q)$ studied by Barbasch and Pand\v zi\'c
\cite[Theorem~5.3]{BP}. In their classification for complex classical
groups \cite[Theorem~1.4]{BDW}, Barbasch, Dong and Wong prove
multiplicity one for the unique \emph{spin-lowest} $K$-type of the
original representation \cite[Definition~2.3 and Theorem~1.6]{BDW}. Dong and Wong
classify the Dirac series for $\mathrm{GL}(n,\mathbb R)$
\cite[Theorem~4.1]{GLR} and compute indices for certain families
on $\mathrm{Sp}(2n,\mathbb R)$ and $\mathrm{SO}^*(2n)$
\cite[\S5]{DW2}.

\subsection{Sharp bounds for recovery within a packet}

\begin{proof}[Proof of the bounds in Theorem~\ref{total}]
Fix $\xi\in\mathcal R_{p,q}(\Lambda)$. There are $2^d$ copies
of $E_{\xi-\rho_c}$ in the entire packet. Any family with the same nonzero cohomology shares a constituent,
so its size is at most $2^d$.

Suppose an edge $ij$ joins two intervals whose lengths have the
same parity. The corresponding factor of \eqref{component} has
one term of each parity. Thus for \emph{every} $\xi$ the
packet contributes $2^{d-1}$ copies in each degree. In particular
the bound for identical graded cohomology drops to $2^{d-1}$.
If no such edge exists, every repeated value lies in exactly
one even-length interval. Those intervals are disjoint, and
dividing each into consecutive pairs gives the required matching.
Thus if the support has no matching covering the repeated
values, every packet has an edge of the first kind and the
smaller bound holds in every packet.

For sharpness, the packet of singleton intervals realizes all
$2^d$ choices for $\xi$ on distinct representations. Each has
only that type, with multiplicity one, since the signature of
a singleton fixes its sign. This proves sharpness without the grading.
If no matching
exists, exactly half of these members contribute in each
degree, attaining the graded bound as well.

Now take a matching and omit any pair consisting of two single
values. Use its pairs as intervals of length two, making every
unused occurrence a singleton. Each repeated value is in a pair
and in a singleton. The sign on the singleton determines that
on its other copy. Each pair has at most one further sign to
determine, which its signature fixes. Consequently each of the
$2^d$ choices for $\xi$ gives a different member with cohomology
exactly $E_{\xi-\rho_c}$. All shifts in \eqref{component} are
even. This proves the graded bound, with the same packet giving
equality for every $\xi$.
\end{proof}

\begin{cor}\label{recovery}
At regular infinitesimal character, the set of types in nonzero
Dirac cohomology determines the irreducible unitary representation
of $\mathrm U(p,q)$. For every $d\geqslant1$ there is a packet on
$\mathrm U(2d+2,d)$ with $2^d$ different members having identical
nonzero graded Dirac cohomology.
\end{cor}
\begin{proof}
Any type recovers $\Lambda$ by \eqref{hp-identity}. In the regular case all
intervals are disjoint. Form a graph on the entries of $\Lambda$,
joining two entries if their transposition carries one observed
plus set $P$ to a different observed plus set. Within a block of both signs every such
exchange can occur, and between blocks no exchange is possible.
The nonsingleton components are therefore precisely the mixed
blocks. A single plus set recovers their signatures and the signs
of the remaining entries. We can refine every one-sign block
into singletons without changing the representation, by compact
Borel--Weil and induction in stages \cite[Corollary~11.86(a)]{KV}.
Indeed the compact step is concentrated in its middle degree.
For the normalized functors the two top exterior twists multiply
to the twist for the refined parabolic. This recovers a realization
of the representation.

For the second assertion take $\mathrm U(2d+2,d)$ and
the interval $[0,2d+1]$ together with singletons at
$1,3,\ldots,2d-1$, translating all entries by the same amount
to satisfy \eqref{lattice}. Every single value must be plus,
so $\mathcal R_{2d+2,d}(\Lambda)$ has one element. There are
$d$ edges of weight one. All $2^d$ contributing modules have
this one type with multiplicity one. Since the long interval
has even length, all the shifts in \eqref{component} are even.
\end{proof}

\Needspace{10\baselineskip}
\begin{example}\label{example-2}
Let $G=\mathrm U(2,2)$ and let $\Lambda$ consist of two copies of
$I=[-1/2,1/2]$. The only possible type is $E_0$. In the packet
with intervals $I,I$, the three contributing members have
multiplicities $1,2,1$ in degrees even, odd, even, respectively,
as the plus count of the first interval runs from zero to two.
Replace one interval by its two singletons. Now four members
contribute one copy each, all in even degree. Both packets give
$4E_0$ after forgetting the grading. Their sums of indices
are $0$ and $4E_0$, respectively.
\end{example}

\subsection{An orthogonal basis for the elliptic pairing}\label{ellsec}

Example~\ref{example-2} shows that sums of indices can distinguish
packets even when the sums of cohomologies agree. We now compare
these indices with arbitrary component group weights. Fix $\Lambda$
satisfying \eqref{lattice} with no value of multiplicity greater
than two. Take the direct sum over all \emph{ordered} signatures
$p+q=n$, with isomorphic real forms in different summands kept
separate. In each summand take the complexified Grothendieck group
of finite-length modules at $\Lambda$, modulo the radical of the
elliptic pairing. Extend the index linearly from the irreducibles. Write $\mathcal L_\Lambda$ for the resulting
orthogonal sum. By Renard \cite[Theorems~4.1 and~5.1]{Ren},
the elliptic pairing agrees with the pairing of Dirac indices
and with the Euler--Poincar\'e pairing. Here we extend the pairings
sesquilinearly from classes of irreducibles. The groups are
connected and have compact Cartan subgroups, as required there.

For each distinct value $x$ in $\Lambda$ take two orthonormal
vectors $e_x^+,e_x^-$, using mutually orthogonal planes. Identify
$E_{\xi-\rho_c}$, for $\xi=(P\mid Q)$, with the exterior monomial
\[
             \bigwedge_{x\in P} e_x^+\ \wedge\
             \bigwedge_{x\in Q} e_x^- ,
\]
in decreasing order in each row. Under this identification the
index embeds $\mathcal L_\Lambda$ isometrically into the span
of these monomials by \eqref{hp-identity}. It is onto. Indeed, using
singleton intervals with the signs prescribed by $\xi$ gives
the desired type up to sign by Theorem~\ref{formula}.

Set $s_\psi:=((-1)^{b_i-1})_i$, representing the image of $-1$ in
the Arthur $\mathrm{SL}_2$. For a choice of signs $a=(a_i)_{i\in V}$
put
\[
  Z_\psi(a):=\sum_{p+q=n}\ \sum_{X\in\Pi_\psi(p,q)}
            \epsilon_X(s_\psi a)[X]\ \in\mathcal L_\Lambda .
\]
For each signature with $p\geqslant q$, these coefficients agree up to a
common sign with the packet weights on the split group. Indeed extend $a$
by $+1$ on the $h$ summands $S_{2j}\boxtimes S_1$ of $\psi^L$
indexed by $1\leqslant j\leqslant h$ to obtain $\tilde a$.
By \eqref{comparison-signs},
\[
 \langle s_{\psi^L}\tilde a,\Phi(X)\rangle_{\psi^L}
             =\left(\prod_i a_i^{b_i}\right)\epsilon_X(s_\psi a),
\]
since $b_i(b_i-1)$ is even. This compares the weights on the
subset in \eqref{packetimage}.

The signs $a_i$ partition the intervals into two sublists with
multisets of entries $\Lambda_+$ and $\Lambda_-$.

\begin{thm}\label{exterior}
Put $c_i'=b_i\sum_{j<i}b_j+\binom{b_i}{2}$. With the intervals
in the order of Section~\ref{sec:real} and their entries in decreasing order,
\begin{equation}\label{wedge}
 \operatorname{DI}(Z_\psi(a))=
 \left(\prod_i\big((-1)^{b_i-1}a_i\big)^{c_i'}\right)
 \bigwedge_i\ \bigwedge_{x\in I_i}(e_x^++a_i e_x^-).
\end{equation}
This vector is nonzero exactly when both $\Lambda_+$ and
$\Lambda_-$ are regular. In that case $Z_\psi(a)$ is determined
up to sign by the ordered pair $(\Lambda_+,\Lambda_-)$.
As $\psi,a$ vary, one representative for each such pair gives
an orthogonal basis of $\mathcal L_\Lambda$, with every squared
norm equal to $2^n$.
\end{thm}

\begin{proof}
Expand the exterior product. A term survives precisely when no
value occurs twice under the same sign. Its sign upon sorting is $\operatorname{sgn}
(\tau)$, and its scalar before sorting is $\prod_i a_i^{q_i}$.
On the representation side multiply \eqref{sign} by
$\epsilon_X(s_\psi a)$. Since
$p_iq_i\equiv(b_i-1)q_i\pmod 2$, the two signs involving $q_i$
cancel, leaving exactly \eqref{wedge}.

Equal values must come with opposite $a_i$ for their factors
to be independent. In the nonzero case reordering the factors
changes only an overall sign. The vectors $e_x^+\pm e_x^-$ are
orthogonal of squared norm two. Distinct regular splittings
therefore give orthogonal exterior monomials of squared norm
$2^n$. The singleton parameter realizes every splitting, and
there are $2^{n-2d}$, one for each choice on the single values.
This is also the number of basis monomials indexed by all $\xi$.
\end{proof}

The vectors obtained by summing a packet with all coefficients
one span a subspace whose dimension is the number of matchings
of consecutive values covering all the doubled values, including
matchings that also pair two single values.
Indeed take $a=s_\psi$. In a nonzero term the negative multiset
is the union of the disjoint even-length intervals. It contains
every doubled value and has a unique partition into consecutive
pairs, obtained successively from the least remaining value.
Conversely use the pairs of any such matching as rows and take
singletons for the remaining occurrences. The resulting basis
lines are distinct by Theorem~\ref{exterior}.

There is a corresponding formula on a fixed real form. For two
nonzero vectors of Theorem~\ref{exterior}, let $r$ be the number
of single values on which their splittings disagree. Up to one
overall sign independent of $(p,q)$, the elliptic pairing of
their projections to $\mathrm U(p,q)$ is
\[
                  4^d [z^{q-d}](1-z)^r(1+z)^{n-2d-r}.
\]
Indeed each doubled value contributes a factor of two to both
indices and uses one minus position. Each single value put in
the minus row contributes the product of the two signs. Sorting
introduces the same sign in both expansions once the values are
ordered alike.

\subsection{A Hall criterion for nonvanishing}

We now count the members with nonzero cohomology, allowing
their types to vary. As in Section~\ref{sec:across}, we assume
$\mathcal R_{p,q}(\Lambda)\ne\varnothing$.

\begin{prop}\label{halltest}
A block signature $(p_i,q_i)_i$ contributes a member with nonzero
Dirac cohomology if and only if every subset $B$ of block
indices satisfies
\begin{equation}\label{hall}
    \sum_{\substack{i<j\\ i,j\in B}} |I_i\cap I_j|
           \ \leqslant\ \min\left\{\sum_{i\in B}p_i,\sum_{i\in B}q_i\right\}.
\end{equation}
\end{prop}

\begin{proof}
By Theorem~\ref{formula}, it suffices to
test whether the required signs can be assigned. In particular, each
doubled value must receive opposite signs. Thus every value
doubled inside $B$ uses one sign of each kind there, proving
necessity of \eqref{hall}.

For sufficiency, let $d$ be the number of doubled values and $s$
the number of single values. Make a bipartite graph with one vertex
for each distinct value on the right. On the left place $p_i$ copies
of block $i$, each adjacent to the values in $I_i$. Add $q-d$
vertices adjacent to all single values. The number added is
nonnegative by \eqref{hall} for the full set, and each side has
$d+s$ vertices. In a perfect matching, the copies of the blocks
choose the plus entries and the extra vertices take the unused
single values.

For a subset of the left vertices let $B$ consist of the blocks
with at least one selected copy. In particular, blocks with
$p_i=0$ lie in $B^c$. Write $e(B)$ for the left side of
\eqref{hall}. If no extra vertex is selected, the neighborhood
has size $\sum_{i\in B} b_i-e(B)\geqslant\sum_{i\in B}p_i$.
Otherwise it contains all single values and all doubled values
except those internal to $B^c$. Its size is
\[
 s+d-e(B^c)\ \geqslant\ s+d-\sum_{i\in B^c}p_i
      = q-d+\sum_{i\in B}p_i .
\]
In either case the neighborhood is at least as large as the
chosen subset. Hence the required sign assignment exists. By
Theorem~\ref{formula} the corresponding module is nonzero,
hence irreducible unitary.
\end{proof}

When both endpoints decrease weakly, only neighboring blocks can
meet. Otherwise an intermediate interval would give a third copy.
It then suffices to check consecutive subsets in \eqref{hall}, by
additivity over their disjoint runs. These are precisely the
inequalities of \cite[Definition~5.4]{Du}.

\paragraph{A proper subset can be decisive.}
For $\mathrm{U}(4,3)$ take
\[
 \begin{array}{c|cccc}
      I_i&[3,3]&[2,3]&[1,2]&[0,1]\\
      (p_i,q_i)&(1,0)&(1,1)&(2,0)&(0,2).
 \end{array}
\]
The determinant exponents are $0,1,2,3$. The endpoints decrease
weakly. The first three blocks have only one minus position
for two doubled values, so $H_D=0$ by \eqref{hall}.
Yet the module is nonzero. To check this directly, use
Theorem~\ref{clan-rule} below. The list is already sorted.
The two terms with fixed signs in the second block vanish,
one at level $3$ and the other at level $2$. The term pairing
positions $2,3$ survives with coefficient one. Thus the two
multiplicity conditions alone do not suffice, as Du
\cite[p.~21]{Du} observed concerning \cite[Remark~5.8]{DW}.

\subsection{Counting members of a packet}

Keep the notation of Section~\ref{sec:across}. Write $s_i$ for the
number of single entries in $I_i$. For $F\subseteq E$ let $\pi(F)$
denote the components of $(V,F)$, including isolated vertices.

\Needspace{13\baselineskip}
\begin{prop}\label{packetcount}
The number of distinct members of $\Pi_\psi(p,q)$ with
nonzero Dirac cohomology is
\begin{equation}\label{packetpoly}
  [z^{p-d}]\sum_{F\subseteq E}
     \left(\prod_{e\in F}m_e\right)
     \prod_{C\in\pi(F)}(1+z+\cdots+z^{\sum_{i\in C}s_i}) .
\end{equation}
\end{prop}

\begin{proof}
At vertex $i$ the single entries can receive any number of plus
signs from $0$ to $s_i$. Each edge $e$ distributes $m_e$ more
plus signs between its endpoints. Count each resulting
vector of plus counts once, giving it weight $z$ to the power
of its total. Denote the sum by $H_G$ for the forest $G=(V,E)$. By the packet formula
\cite[Theorem~4.1]{MR} the required number is $[z^p]H_G$.

Delete $e=ij$, keeping all single capacities $s_i$ unchanged.
In $G-e$ fix the counts at all vertices other than $i,j$ and
fix the sum $p_i+p_j$. The possible $p_i$ form an integer interval or
the empty set. Indeed \eqref{hall}, with the vertex sizes
adapted to $G-e$, gives bounds with coefficients $0,1,-1$
on $p_i$, besides $0\leqslant p_i\leqslant b_i$ and $0\leqslant p_j\leqslant b_j$.
The matching proof uses only vertices, edges and capacities,
so it applies after either deletion or contraction. Restoring $e$ adds exactly $m_e$ points to each nonempty
interval and increases $p_i+p_j$ by $m_e$.
Nonempty intervals correspond bijectively to vectors on the
contracted graph $G/e$ with capacity $s_i+s_j$ at the new
vertex. Indeed its single entries can be divided between the
two original vertices and every other edge retains its original
endpoints on lifting. Consequently
\[
                   H_G=z^{m_e}(H_{G-e}+m_e H_{G/e}).
\]
There are no loops during these operations on a forest. With
no edges the polynomial is $\prod_i(1+\cdots+z^{s_i})$.
Expansion gives \eqref{packetpoly}.
\end{proof}

\section{Classification of the Dirac series by signed involutions}
\label{sec:clans}

The preceding count is confined to one packet. Different packets
can have common members. To identify these we attach to every
interval list a linear combination of signed involutions. Its
longest term identifies the representation and detects its support.
Its terms of length zero give the graded Dirac multiplicities.
The first assertion comes from localization, the second from
translation of the Dirac index.

\subsection{An isomorphism test}

A \emph{clan} of signature $(p,q)$ is an involution $w$ of
$\{1,\ldots,n\}$ with a sign at each fixed point. Each transposition
counts for one plus and one minus sign, and the totals are $p$ plus and $q$
minus signs. We call a transposition a pair and write
\[
 \ell(c):=\frac{\operatorname{inv}(w_c)+\#\{\text{pairs of }c\}}{2}
\]
for the length of a clan $c$ with underlying involution $w_c$.
Write $e_c$ for its basis vector in the free abelian group on clans.
A pair $(a,b)$, $a<b$, crosses the cut at $j$ if $a\leqslant j<b$.
The clan is \emph{fully supported} if a pair crosses each cut
$1\leqslant j<n$.

Here is the rule for an interval list with signatures $(p_i,q_i)$.
It is useful even without a bound on the multiplicities in $\Lambda$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each block form the vector
\[
        \sum_{c\text{ of signature }(p_i,q_i)}
                        (-1)^{p_iq_i+\ell(c)}e_c .
\]
Multiply in block order by concatenating clans. Attach to the
positions the interval entries, decreasing within each block.
\item Sort the entries into decreasing order by swapping adjacent
inverted entries. At each swap apply the operator in the middle
column of Table~\ref{tab:rules} to the vector.
\item At each wall, that is, at two adjacent equal entries,
use the last column. Continue until every wall fixes the
vector, and denote the result by $v$.
\end{enumerate}
In the table, $c'$ exchanges the two positions, carrying along any
incident pairs. The clan $b$ joins two fixed positions into a pair,
and $c_{+-},c_{-+}$ replace a pair by opposite signs.
\begin{table}[ht]
\centering
\begin{tabular}{lll}
\hline
Positions $j,j+1$ & Swap & Equal entries\\
\hline
Equal fixed signs & $-e_c$ & $0$\\
Opposite fixed signs & $e_b-e_{c'}$ & $e_c$\\
Paired together & $e_c$ & $e_{c_{+-}}+e_{c_{-+}}$\\
All other cases & $e_{c'}$ & The shorter of $e_c,e_{c'}$\\
\hline
\end{tabular}
\caption{Operations on a basis term. In the last row the shorter
clan has $w(j)<w(j+1)$.}\label{tab:rules}
\end{table}

\Needspace{15\baselineskip}
\begin{thm}\label{clan-rule}
For $A_{\mathfrak q}(\lambda)$ in the mediocre range, the rule
is independent of all choices of swaps and wall reductions. Its vector vanishes exactly when
the module vanishes. Otherwise it has a unique longest term
$e_{c_*}$, with coefficient one.
\begin{enumerate}[label=(\arabic*),ref=\arabic*]
\item The pair $(\Lambda,c_*)$ determines the module up to
isomorphism, and conversely. The simple root at $j$ is in its
support exactly when a pair $(a,b)$ of $c_*$ satisfies $a\leqslant j<b$.
\item For $\xi=(P\mid Q)$ as in Theorem~\ref{formula}, read the
dominant list by the signs in a clan without pairs. Write
$c\mapsto\xi$ if this gives $P,Q$. Put
\begin{equation}\label{reading}
 h_\xi=\sum_{c\mapsto\xi}
   (-1)^{\#\{i<j:\ c_i=-,\ c_j=+\}}[e_c]v .
\end{equation}
The even and odd multiplicities at $\xi-\rho_c$ are
$\max(h_\xi,0)$ and $\max(-h_\xi,0)$, respectively.
\end{enumerate}
\end{thm}

At fixed $\Lambda$, one can also distinguish the representations by
the tableaux for the annihilator and the associated variety
\cite[Theorems~6.1 and~7.9, Remark~7.11 and Corollary~7.12]{Trapa}.
The rule above gives the supporting orbit directly. We prove
Theorem~\ref{clan-rule} in the next three subsections. The
coefficients before the final reduction will also be needed in
Section~\ref{sec:fs}.

\subsection{Coherent continuation on the flag variety}

On the flag variety $\mathcal B$ of $\mathrm{GL}(V)$ we use flags
$V=V_0\supset\cdots\supset V_n=0$ of successive one-dimensional
quotients. The centralizer of $J$ is $K_{\mathbb C}$. We may choose
a basis adapted to a flag so that $J$ interchanges the two basis
vectors of each pair
and acts by the indicated signs on the rest. Indeed, the
bigraded quotients of the filtrations $V_\bullet,JV_\bullet$
are one-dimensional at the positions $(i,w(i))$ of a permutation
matrix, and zero elsewhere. The involution $J$ exchanges the
two filtrations. Choose exchanged lifts off the diagonal and
eigenvector lifts on the diagonal. This proves the assertion and
identifies the $K_{\mathbb C}$-orbits on $\mathcal B$ with clans. A stabilizer is the invertible locus in the space of
flag-preserving endomorphisms commuting with $J$, hence connected.

The dimension of the orbit $\mathcal O_c$ is $d_0+\ell(c)$, with
$d_0=\binom p2+\binom q2$. In fact the endomorphisms preserving
both flags have dimension $n(n+1)/2-\operatorname{inv}(w_c)$.
On this space conjugation by $J$ has trace
$((p-q)^2+\#\{\text{fixed points}\})/2$, by counting the matrix
units fixed up to sign. Taking the invariant part gives the
stabilizer dimension.

At the regular character $\rho_n$ use Beilinson--Bernstein
localization \cite[(8.1)]{DV} and take Euler characteristics of
stalks under the perverse de Rham convention
\cite[Theorem~7.2.5]{HTT}. Set
\[
             e_c=(-1)^{\dim\mathcal O_c}\mathbf 1_{\mathcal O_c}.
\]
This identifies the Grothendieck group with the group above.
Indeed the simple objects are the intersection complexes of orbit
closures with trivial local system, by connectedness of the
stabilizers. They have leading term $e_c$ and all other terms on
strictly smaller orbits in the closure.

Let $M$ be a $K_{\mathbb C}$-equivariant coherent $\mathcal D$-module
on $\mathcal B$. For $\mu\in\rho_n+\mathbb Z^n$, the Euler class of
$R\Gamma(M\otimes\mathcal O(\mu-\rho_n))$ is the value
at $\mu$ of the coherent family through $[\Gamma M]$. Indeed the
center acts on the twisted differential operators through
the character $\mu$ \cite[\S2.1, p.~3252]{DMB}.
For finite generation, twist a good filtration of $M$
\cite[Definition~2.1.2 and Theorem~2.1.3(i)]{HTT} by the same line bundle.
The associated graded of each cohomology module is a subquotient of the
cohomology of the associated graded sheaf. The latter is finite over $S(\mathfrak g)$
by properness of the moment map $T^*\mathcal B\to\mathfrak g^\vee$.
Tensoring by a finite-dimensional
algebraic representation amounts to tensoring the sheaf by a
trivial vector bundle with its equivariant structure. A Borel-stable flag
of that representation gives a $G_{\mathbb C}$-equivariant
filtration of the bundle by its weight lines. The diagonal
infinitesimal action preserves this filtration after tensoring
with the twisted module. Taking Euler classes gives the
coherent family identity. Uniqueness follows from
\cite[Theorem~2.8.2]{AIMV}. Denote evaluation by $T_\mu$.

Let $\pi:\mathcal B\to\mathcal B_j$ forget the $j$-th step. On
constructible functions, coherent continuation at $s_j$ is
\begin{equation}\label{fiber-reflection}
            S_j f=f-\pi^*\pi_*f ,
\end{equation}
where the pushforward integrates Euler characteristic on the
projective line. For the sign, $s_j\rho_n-\rho_n=-\alpha_j$, and
$\mathcal O(-\alpha_j)$ is the relative canonical line. The direct
image of a left $\mathcal D$-module uses the relative de Rham complex
$[M\to\omega_\pi\otimes M]$ in degrees $-1,0$. Consequently the
difference $T_{s_j\rho_n}[M]-T_{\rho_n}[M]$ is the Euler class of
the global sections of $\pi_+M$. Pulling back to $\mathcal B$ by
the ordinary smooth inverse image of left modules does not change
these sections in the derived category, since
$R\pi_*\mathcal O_{\mathcal B}=\mathcal O_{\mathcal B_j}$. Under
de Rham this pullback includes the shift $[1]$, giving the minus
sign in \eqref{fiber-reflection}. Here we use the direct and
inverse image formulas of
\cite[Propositions~1.5.13, 1.5.28 and Theorem~7.1.1]{HTT}.
For the infinitesimal action, each $v\in\mathfrak g$ gives
compatible vector fields on the two flag varieties. Its field
on $\mathcal B$ is thus a global lift of the one on $\mathcal B_j$.
It acts on the relative complex by its action on $M$ and Lie
derivative on relative forms. In a local product this computes
the direct image action for the lift tangent to the base. The
difference between the two lifts is a vertical field, whose Lie
derivative is homotopic to zero by contraction (Cartan's formula).
Thus the Euler class identity holds with the $\mathfrak g$-actions.

To compute \eqref{fiber-reflection}, fix a partial flag in
$\mathcal B_j$ and consider the orbits of its stabilizer in
$K_{\mathbb C}$ on the fiber. If the two
positions have the same fixed sign, the fiber is one orbit.
Opposite signs and the clan pairing those positions give two points
and their complement $\mathbb C^\times$. In the remaining case
the fiber is a point and its affine-line complement. Indeed the
second filtration distinguishes a line in $V_{j-1}/V_{j+1}$
when the two partner levels in the partial flag are different.
The stabilizer preserves that line and induces a Borel subgroup
there. Diagonal scalings and the shear preserving the line lift by
performing the $J$-conjugate operations on the partner vectors.
Equivalently, one extends the shear by adding its $J$-conjugate
matrix unit, which is off this two-dimensional block. The point
corresponds to increasing partner order. These three fiber
decompositions give exactly the middle column of Table~\ref{tab:rules}.

\subsection{Sorting and passing to the walls}

Let $Y$ be the inverse image of the closed partial-flag orbit of
the prescribed Levi signatures, with the block order of \eqref{chain}.
For the trivial inducing character the sheaf is the closed direct
image of the constant module on $Y$. With the descending flag convention the stabilizer of
the base partial flag has Lie algebra $\overline{\mathfrak q}$,
so its quotient in $\mathfrak g$ is $\mathfrak u$.
The class of this sheaf is the initial
vector in the rule. Indeed $Y$ consists of the concatenated clans
and has dimension $d_0+\sum_i p_iq_i$. For a general inducing
character, let $\mu$ be the list of interval entries in block order.
The line bundle twist by $\mu-\rho_n$ gives precisely the desired
determinant characters on the Levi. Since the entries decrease within each
interval, $\mu$ is dominant on the Levi. By \cite[Proposition~8.4]{DV},
sheaf cohomology in degree $S-j$ gives $\mathcal L_j$, with
$S=\dim(\mathfrak u\cap\mathfrak k)$. Applying $T_\mu$ to the
initial vector therefore gives the Euler class of induction
with positive sign in the middle degree. By concentration this
is the class of the module.

If $\Theta$ is a coherent family, $z\mapsto\Theta(s_j z)$ is
the family through its reflected class. Hence
$T_\mu=T_{s_j\mu} S_j$. This proves the sorting step, leaving
evaluation at the dominant list $\Lambda$.

Write $\mathcal C_\Lambda$ for the clans $c$ such that every
operation at a wall of $\Lambda$ fixes $e_c$. We claim that a regular simple
has nonzero image under $T_\Lambda$ exactly when its clan
belongs to $\mathcal C_\Lambda$. By
\cite[Proposition~2.9.2]{AIMV}, a simple is killed exactly when
$S_j$ acts on its class by $-1$ for some wall $j$ of $\Lambda$.
If its orbit is open in the inverse image of its projected orbit,
its closure is the entire inverse image of the projected closure.
The intersection complex is then a shifted smooth pullback and
\eqref{fiber-reflection} acts by $-1$. Otherwise the orbit is a
point in the fiber description. Its leading term acquires a
nonzero term of length one greater under $S_j$. No smaller term
can cancel this, since $S_j$ raises length by at most one. The open orbits correspond exactly to the entries changed by
the last column of Table~\ref{tab:rules}, and the point orbits
to those left unchanged.

In evaluating at $\Lambda$ we have $T_\Lambda S_j=T_\Lambda$
for every wall. Thus the last column consists of valid relations. In the
equal-sign case use that the Grothendieck group is torsion-free.
Each nontrivial replacement kills a term or gives at most two
strictly shorter terms. Thus $\sum_c |[e_c]v|\,3^{\ell(c)}$
decreases whenever a wall changes the current vector $v$.
The surviving simple classes map bijectively to the singular
simple classes by \cite[Proposition~2.9.2(ii)]{AIMV}. After applying the wall operations their leading terms are
unchanged and all other terms have strictly smaller length.
The resulting triangular matrix has diagonal entries one, so
the $e_c$ with $c\in\mathcal C_\Lambda$ map to a basis at
$\Lambda$. Every sequence of reductions preserves $T_\Lambda$
and ends in this basis. This proves uniqueness even for
consecutive walls.

Finally $\Lambda$ is dominant, so global sections are exact
\cite[paragraph following (8.1)]{DV}. Hence a surviving simple
is obtained by taking sections of the line bundle twist of its
original simple sheaf. This twist preserves the supporting orbit,
and the sheaf is uniquely determined by those nonzero sections
\cite[Theorem~2.1]{DMB}. This proves the assertion
about the longest term and
isomorphism in Theorem~\ref{clan-rule}.

The simple-root support of the orbit parameter is the Weyl
support of the relative position of the flag and its $J$-translate,
since the Cartan involution is inner. In the adapted basis that
relative position is $w_{c_*}$. Omitting the simple reflection
at $j$ is equivalent to $w_{c_*}\in
\mathfrak S_j\times\mathfrak S_{n-j}$, that is, to the absence
of any pair across the cut. Equivalently $JV_j=V_j$.
This criterion agrees with the representation-theoretic notion of
full support \cite[p.~556]{Wei}. Indeed $\Lambda$ is real dominant
and the supporting sheaf is simple with nonzero global sections.
By Davis and Mason-Brown \cite[Proposition~2.2]{DMB}, the
representation is cohomologically induced in the weakly good range
from a parabolic of cut $j$ exactly when its projected orbit
contains a point fixed by the Cartan involution. Here the projection
remembers only $V_j$, and being fixed means $JV_j=V_j$.

We will use the following consequence of the orbit description,
\begin{equation}\label{some-full}
 c_*\ \text{is fully supported}\quad\Longleftrightarrow\quad
 \text{some term of }v\text{ is fully supported}.
\end{equation}
In fact the condition $JV_j=V_j$ is closed, so it passes from a
leading orbit to every orbit in its closure. Reduction never
introduces a crossing at a cut crossed by no pair. Indeed, exchanges away from the
cut preserve both sides. At the cut itself the partner order is
already increasing, and replacing a pair by signs can only
remove crossings.

\subsection{Dirac multiplicities from the fixed signs}

For a coherent family based at a regular character, the translation
principle of Mehdi, Pand\v zi\'c and Vogan
\cite[(4.6) and Theorem~4.7]{MPV} keeps the coefficients of the
Dirac index fixed as the arguments of the compact Weyl numerators
vary. On a wall the resulting terms may coincide or vanish.
We check the signs directly in the clan basis.

The functional in \eqref{reading} is unchanged by wall reduction.
Replacing a pair at a wall by $+,-$ or $-,+$ gives the
same two rows with opposite coefficients. Equal fixed signs
at a wall repeat a value in one row. Before reduction we may discard
all paired terms when computing this functional, since a sorting
swap never destroys a pair. On the remaining words a swap acts by
minus the exchange of the signs. Every initial word has coefficient
$(-1)^{\sum p_iq_i}$. The sign of sorting the entries followed by
the sign of putting the plus entries first is $\operatorname{sgn}(\tau)$
in \eqref{sign}. Thus $h_\xi$ is the index
coefficient. Theorem~\ref{formula} gives the two asserted
multiplicities. This completes the proof of
Theorem~\ref{clan-rule}.
\qed

\Needspace{16\baselineskip}
\subsection{Classification without repetitions}

\begin{thm}[Classification]\label{classification}
The following pairs $(\Lambda,c_*)$ parametrize the Dirac series
of $\mathrm U(p,q)$ without repetitions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Take a multiset $\Lambda$ satisfying \eqref{lattice} with
no entry of multiplicity greater than two and at most $\min(p,q)$
doubled values.
\item For each decomposition into intervals in the order of Section~\ref{sec:real}, take
all block signatures with totals $p,q$ satisfying \eqref{hall}.
Keep each distinct longest term $c_*$ from
Theorem~\ref{clan-rule} once at this $\Lambda$.
\end{enumerate}
\end{thm}
\begin{proof}
Corollary~\ref{dirac} and the packet formula of
Section~\ref{sec:real} give all candidates. Proposition~\ref{halltest}
retains precisely those giving nonzero Dirac cohomology.
Theorem~\ref{clan-rule} identifies all coincidences.
\end{proof}

Horinaga \cite[Lemma~4.6 and Theorem~4.7]{Hor} determined all packets
containing a given irreducible unitary lowest-weight representation.
The following test needs no lowest-weight hypothesis or bound on
coordinate multiplicities.

\Needspace{8\baselineskip}
\begin{cor}\label{allpackets}
Let $X$ be irreducible at a fixed character $\Lambda$ satisfying
\eqref{lattice}, and let $c$ index its supporting orbit. For
each interval decomposition of $\Lambda$ in the order of Section~\ref{sec:real}, apply
the rule of Theorem~\ref{clan-rule} to all signatures totaling
$(p,q)$. Keep the decomposition if some nonzero vector has leading
clan $c$. The retained decompositions are precisely the Arthur
parameters whose packets contain $X$. In particular $X$ is unitary
if and only if the list is nonempty.
\end{cor}
\begin{proof}
The packet formula in Section~\ref{sec:real} lists its members
without repetition, and the supporting orbit at $\Lambda$ determines
each irreducible module. Thus Theorem~\ref{clan-rule} gives the
stated membership test. The last assertion is Theorem~\ref{main}.
\end{proof}

\section{Counting fully supported members of the Dirac series}\label{sec:fs}

Write $F_q(p)$ for the number of fully supported members of the
Dirac series of $\mathrm U(p,q)$ up to tensoring by powers of the
determinant. These are the \emph{FS-scattered} representations in the
terminology of \cite[p.~561]{Wei}. We take $p\geqslant q\geqslant1$.
At a fixed $q$, the contribution of a character stabilizes as
we insert more values of multiplicity one between successive
doubled values, or beyond either extreme.

A gap greater than one between successive entries of $\Lambda$
precludes full support. Indeed, no interval crosses the gap. All
higher intervals come first and there is no pair across the gap
in the initial vector, in any sorting step, or in any reduction.
More generally a cut between blocks for which
\begin{equation}\label{visible}
                 \min_{i\leqslant j} v_i\ \geqslant\ \max_{i>j}w_i
\end{equation}
precludes full support. Indeed stable sorting never moves an entry across such a cut,
and wall reduction preserves it.

It follows that, after a determinant twist, it suffices to consider
consecutive levels, with every level occurring once or twice.
The residue of the smallest level is fixed by the group lattice.
Write $d$ for the number of doubled levels, so $d\leqslant q$. In
decreasing order, the multiplicities are
\[
            1^{a_0},2,1^{a_1},2,\ldots,2,1^{a_d},
      \qquad a_j\geqslant0,\qquad 2d+|\mathbf a|=p+q .
\]
Here $|\mathbf a|=\sum_j a_j$. Write $N_q(\mathbf a)$ for the
contribution of this character to $F_q(p)$. It is calculated by
the rule of Theorem~\ref{clan-rule} applied to the retained interval
data, counting each distinct fully supported longest term once.

\Needspace{21\baselineskip}
\begin{thm}[Stability]\label{stability}
For each $d$ put $B_d=2q-d$. Then
\begin{equation}\label{stable}
     N_q(\mathbf a)=N_q\big(\min(a_0,B_d),\ldots,\min(a_d,B_d)\big).
\end{equation}
Consequently, with $s(\mathbf b)=\#\{j:b_j=B_d\}$,
\begin{equation}\label{gf}
 \sum_{p\geqslant q} F_q(p)t^p =
 \sum_{d=0}^q\ \
 \sum_{\substack{\mathbf b\in\{0,\ldots,B_d\}^{d+1}\\
                         2d+|\mathbf b|\geqslant 2q}}
        N_q(\mathbf b)\frac{t^{2d+|\mathbf b|-q}}{(1-t)^{s(\mathbf b)}} .
\end{equation}
For $p\geqslant q^2+1$, the contribution with exactly $d$ doubled
values is a polynomial in $p$ of degree at most $d$, with
coefficient of $p^d$ equal to
\[
             \begin{cases}
                 2^d/d! & d<q,\\
                 (2^q-q-1)/q! & d=q .
             \end{cases}
\]
In particular $F_1(p)=1$ for all $p\geqslant1$. For fixed $q\geqslant2$,
$F_q(p)$ is eventually a polynomial of degree $q$.
\end{thm}

\subsection{Coefficients before wall reduction}

We record explicitly what the swaps of Table~\ref{tab:rules} do.
Let $\sigma$ be the stable sorting permutation. On the sorted
list write $i(a)$ for the original block of position $a$. Give each
block a variable $x_i$ recording minus signs. For a clan $c$ put
\begin{align}
 W_c(\mathbf x)&:=
   \prod_{\text{fixed minus }a}x_{i(a)}
   \prod_{\substack{(a,b)\text{ a pair}\\a<b}}
                        D_{i(a),i(b)},\label{weight}\\
 D_{ij}&:=\begin{cases}
 x_i & i=j,\\
 x_i+x_j & i>j,\\
 0 & i<j .
 \end{cases}\nonumber
\end{align}

\begin{lemma}\label{beforewalls}
After sorting and before reducing, the coefficient of $e_c$ is
\begin{equation}\label{beforecoeff}
   (-1)^{\sum_i p_iq_i+\ell(c)}\operatorname{sgn}(\sigma)
               [\textstyle\prod_i x_i^{q_i}] W_c(\mathbf x).
\end{equation}
\end{lemma}
\begin{proof}
Use the basis $(-1)^{\ell(c)}e_c$. In a reduced sorting sequence
two entries cross at most once. They cannot already be paired when
they cross. An original pair lies within one block, and a new pair
can be created only at the crossing of its two entries. Thus every
swap contributes a common minus sign in this basis. In addition to
exchanging the positions, a swap of two opposite fixed signs can
join them. Each final pair in one block must have been present
initially, using one minus sign there. A pair in different blocks
requires an inversion, and either endpoint could initially have
held the minus sign. For a prescribed final clan these choices are
independent, since its pairs are disjoint. They give exactly
\eqref{weight}.
\end{proof}

No pair in a nonzero term of \eqref{beforecoeff} joins equal
levels. Stable sorting puts the two distinct block indices in
increasing order, so such a pair would contribute a zero factor.
Since all multiplicities are at most two, the walls are disjoint.
Exchanging positions at one wall cannot create a pair within
another. Thus the third row of Table~\ref{tab:rules} never applies
during reduction here. Each step kills a term, fixes it, or
exchanges two positions and decreases length by one.

\subsection{Proof of stability}

We may use all orders in the mediocre range. They give only
irreducible unitary modules or zero, and the preceding results
apply to them. This choice is convenient because the order
condition compares endpoints separately and is unaffected by
stretching a run of single levels. We discard all data satisfying
\eqref{visible} at some cut.

Every nonempty run of single levels now lies entirely in one
block. Indeed, otherwise at two successive single levels in
different blocks no interval could bridge the gap. The higher
intervals would all come before the lower ones by the mediocre
condition, giving a cut. Thus shortening any run longer than $B_d$ to length $B_d$
preserves the incidences of the intervals and the order of
their endpoints. Keep every minus count
$q_i$ fixed, adjusting the plus counts. This operation is reversible
because a shortened block still has at least $B_d\geqslant q$ entries.
When shortening a run, delete only entries with a plus sign.
There are enough since at most $q$ entries are minus. Conversely,
insert plus signs. The cuts in \eqref{visible} are unchanged.
The new total is at least $2q$, since a truncated run and the
doubled levels alone supply $B_d+2d$ entries.

It remains to check both isomorphisms and full support.
For $c\in\mathcal C_\Lambda$, at most $2q$ positions are
paired or carry a fixed minus sign. At least one position of
each doubled level is among them, since two fixed plus signs
at a wall give zero. Thus at most $2q-d$ of these positions
lie at single levels.

For each such $c$ let $\bar c$ record the result of erasing the
fixed plus signs in every run of single levels. Keep the run
boundaries, the order of the remaining positions, both positions
of every doubled level, and all pairs and remaining signs.
Since $B_d=2q-d$, every $\bar c$ still fits after truncation.
Inserting fixed plus signs anywhere within the original runs
recovers all possibilities. The conditions at the walls depend
only on the signs and the relative order of the partners there.
Thus the possible $\bar c$ are the same for the two lists.

For each list of intervals and signatures multiply the coefficient
of $e_c$ by $(-1)^{\ell(c)}$ and omit the common sign in
\eqref{beforecoeff}. Before the wall operations, the coefficient
depends only on the data retained in $\bar c$, since \eqref{weight}
uses only pairs, fixed minus signs and their block indices.
The same holds after the wall operations. Indeed, an exchange
introduces a minus sign in this normalization. For a given
$c\in\mathcal C_\Lambda$, all terms contributing to $e_c$ differ
from it only by exchanges within doubled levels. Their number
and their signed contributions are independent of the erased
positions.

By Theorem~\ref{clan-rule}, at a fixed character two nonzero simple
classes coincide exactly when their vectors are proportional.
To test proportionality of the normalized vectors it suffices to
compare one coefficient for each $\bar c$. Thus truncation
preserves the partition into isomorphism classes.

By \eqref{some-full} we only need the existence of a fully supported
clan with nonzero coefficient. In such a clan we may delete the
excess fixed plus signs without destroying a crossing of any
remaining cut. Conversely, in a shortened run of length at least two, insert the
required fixed plus signs between two consecutive positions of
that run. A pair crossing their cut crosses every new cut.
If $B_d=1$, then $q=d=1$. A fully supported clan would have a
single pair joining the two extreme positions and all remaining
signs plus. To avoid two fixed plus signs at the doubled level,
one endpoint must lie there. Its partner order at that level
would be decreasing, so the wall operation would change the clan.
If both extremes lie at the doubled level, the wall operation
replaces their pair by opposite signs. Thus neither case gives
full support. The nonzero coefficients used in the argument are
preserved up to sign.
This proves \eqref{stable}. Summing independently over the lengths
at least $B_d$ gives \eqref{gf}. In particular the degree of the
eventual polynomial is at most $q$.

\subsection{Isolated double values}

Assume every $a_i>0$. We claim that
\begin{equation}\label{isolated}
       N_q(\mathbf a)=
       \begin{cases} 2^d & d<q,\\
                      2^q-q-1 & d=q .
       \end{cases}
\end{equation}
The doubled levels are interior and no two are adjacent. At any
one of them, some interval must extend strictly to both sides.
Otherwise all intervals ending or beginning there, and those above
or below, admit a separated cut. To see this in the presence of a
singleton at that level, put the singleton on either side compatible
with the order. An interval strictly above at one end and meeting
the level at the other must precede an interval extending strictly
below from it. Since the levels immediately to either side are
single, the intervals through successive runs must be one and
the same. Thus there is one interval containing all levels, and
one singleton for each repeated level.

The $2^d$ sign choices on the singletons determine the signature
of the long interval. Each extends to a sign assignment, since the single levels
can be given $p-d$ plus signs and $q-d$ minus signs. In the order of Section~\ref{sec:real}
these choices give distinct representations by
\cite[Theorem~4.1]{MR}. When $d<q$, pair the highest and lowest
levels in \eqref{beforecoeff}, using one sign of each kind.
Leave the other positions fixed, with opposite signs on every
doubled level and the remaining signs on single levels.
This term survives with coefficient of absolute value one. Indeed
no wall meets the pair, and no other term can reduce to this one.
It crosses every cut, proving full support by \eqref{some-full}.

Now let $d=q$. Every single level is plus. Move the long interval
to the front, reversing the sign of each singleton it passes
and adjusting the long signature as in Lemma~\ref{swap}.

We check that each move preserves the module. In
\eqref{beforecoeff} write $x,y$ for the long interval and
the singleton. Reduce their common wall first. The factors
in \eqref{weight} for the two positions at this level are
the columns $(A,B)$ when the long interval comes first and
$(C,A)$ in the other order, where
\[
 \begin{array}{c|ccc}
                         &A&B&C\\ \hline
  \text{fixed plus}      &1&1&1\\
  \text{fixed minus}     &x&y&y\\
  \text{paired higher in the long row}&x&0&x+y\\
  \text{paired lower in the long row}&x&x+y&0
 \end{array}
\]
For a partner from a different singleton with variable $z$,
append the row $(x+z,y+z,y+z)$ if there is an inversion and
a zero row otherwise. Adjacency ensures that the inversion
condition is the same in all columns.

If either position is paired, wall reduction takes the difference
of the two assignments up to a common sign, since their lengths
differ by one. Thus the local factors are the corresponding
two-row minors. They agree after applying
$f(y)\mapsto(y/x)f(x^2/y)$ to the second order, since
\[
                 (y/x)C(x^2/y)=(1+y/x)A-B.
\]
For two fixed positions equal signs give zero and opposite
signs give $x$ and $y$, exchanged by this substitution.
The substitution reverses the singleton sign and preserves the
total minus count. The sorting sign changes by $(-1)^{N-1}$
for a long interval of length $N$, since its common level
with the singleton is not crossed. The factor
$(-1)^{\sum_i p_iq_i}$ changes by the same sign. The vectors
therefore agree after this reduction, proving the isomorphism
by Theorem~\ref{clan-rule}.

We again obtain every sign word, read from the highest
repeated level to the lowest. Suppose first that the word is
$+^a-^{q-a}$. Move the first $a$
singletons before the long interval. All singletons are now minus
and the long interval is entirely plus. In \eqref{beforecoeff}
every pair must therefore join a singleton to the long interval
at an inversion. A singleton before it can join only a strictly
higher level and a singleton after it only a strictly lower one.
There is a cut between the two groups. If one group is empty
the extreme single level on that side is fixed. Thus no term
has full support, even after reduction.

Conversely, suppose a higher singleton $h$ is minus and a lower
one $k$ is plus. We exhibit a nonzero fully supported term.
Pair the highest and lowest levels. Join one position at $h$
to one at $k$, leaving the other position at each of these
levels fixed plus. Choose the endpoints so that the
partners occur in increasing order at both walls. At every other doubled
level use the given singleton sign and the opposite sign on the
long interval, and leave all other positions fixed plus.

Write $x$ for the variable of the long interval and $x_h,x_k$
for the singleton variables. The extreme pair gives $x$.
For the second pair the four choices of endpoints, in the order
long interval then singleton at each level, have factors
\[
                         \begin{pmatrix}
                            x&0\\ x+x_h&0
                         \end{pmatrix}.
\]
Reduction takes their alternating sum up to a common sign,
since each wall exchange changes length parity. This gives
$\pm x_h$. The other fixed minus positions supply the remaining
monomial, so the required coefficient is $\pm1$.
The extreme pair crosses every cut. By \eqref{some-full} this
proves full support. Precisely the $q+1$ words $+^a-^{q-a}$
are excluded, proving \eqref{isolated}.

In particular the packet in Corollary~\ref{recovery} contains
exactly $2^d-d-1$ fully supported members. They all have the
same irreducible graded Dirac cohomology.

\subsection{Eventual polynomiality}

Fix $d$ and suppose $p+q-2d>0$. There are
$\binom{p+q-2d-1}{d}$ positive compositions of $p+q-2d$ into
$d+1$ parts. Multiplying by the common value in \eqref{isolated}
gives a polynomial with the asserted leading coefficient. For the remaining terms in \eqref{gf} at least one
$b_i$ is zero. Put $c=2d+|\mathbf b|-q$ and $s=s(\mathbf b)\leqslant d$.
If $s>0$, the coefficient of $t^p$ in $t^c/(1-t)^s$ equals the
polynomial $\binom{p-c+s-1}{s-1}$ for $p>c-s$, including the
possible zeros below $c$. If $s=0$, it is zero for $p>c$.
In either case
\[
            c-s\leqslant 2d+d(2q-d-1)-q=q^2-(q-d)(q-d+1)\leqslant q^2 .
\]
This proves the bound. For $q=d=1$ the wall at the doubled
level already ruled out full support in the proof of
\eqref{stable}. Without doubles the only list without a cut is
a single interval, giving the trivial representation up to
determinant twist. This completes the proof of Theorem~\ref{stability}.
\qed

\Needspace{13\baselineskip}
\subsection{The groups \texorpdfstring{$\mathrm U(p,2)$ and $\mathrm U(p,3)$}{U(p,2) and U(p,3)}}

For $q=2,3$ the polynomial already gives the count from $p=q$
onwards. The first formula recovers \cite[Theorem~4.12]{Wei}.

\begin{cor}\label{smallrank}
For the indicated ranges one has
\[
\begin{aligned}
 F_2(p)&=1+p+\binom p2 &&(p\geqslant2),\\
 F_3(p)&=5+p+2\binom p2+4\binom p3 &&(p\geqslant3).
\end{aligned}
\]
\end{cor}
\begin{proof}
For these two values of $q$, the finite calculation in \eqref{gf}
gives the same $N_q(\mathbf b)$ for every tuple with a given
binary word. We obtain the word by replacing each positive $b_j$
by $1$. The table gives its
nonzero values for words with at least one zero, up to reversal.
The all-positive case is \eqref{isolated}.
\[
\begin{array}{c|rrrrrrr}
 q\ \backslash\ \text{word} &001&101&0000&0001&0011&1001&1011\\ \hline
 3&1&7&2&4&2&12&7
\end{array}
\qquad
\begin{array}{c|rrr}
 q\ \backslash\ \text{word} &000&001&101\\ \hline
 2&1&1&2
\end{array}
\]
To compute the table, observe that the inner sum of
\eqref{gf}, taken over all $d$, has $41$ tuples for $q=2$ and
$404$ for $q=3$. Of these, $23$ and $236$, respectively, contain
a zero. For each such tuple proceed as follows.
\begin{enumerate}[label=\textup{(\roman*)},ref=\roman*]
\item\label{step:runs} Give each nonempty single run capacity one and each doubled
level capacity two. Starting at the first site of positive capacity,
take an interval ending at any site up to the next exhausted site,
excluding that site. Subtract one throughout the interval and recurse
until all capacities vanish. Keep intervals of equal upper endpoint
in decreasing order of length. Expand each run to its given length.
\item\label{step:mark} Sort in the order of Section~\ref{sec:real} and discard lists with a cut
\eqref{visible}. Place a minus at one copy of each double and
at $q-d$ single levels, in all possible ways. Keep each vector
of block totals once per list. This gives respectively $55$ and
$1806$ inputs over the tuples containing a zero.
\item\label{step:set} For each tuple start with an empty set. For each input apply
Table~\ref{tab:rules} and insert the longest clan if its first
$j$ positions contain a partner greater than $j$ for every $j<n$.
Record the size of the set.
\end{enumerate}
Step~\textup{(\ref{step:runs})} suffices by the single-run observation in the proof of
Theorem~\ref{stability}. Step~\textup{(\ref{step:mark})} imposes exactly the conditions on
the signs, and Step~\textup{(\ref{step:set})} uses Theorem~\ref{clan-rule}.

To sum the table, put $u=t/(1-t)$. In
$G_q(t)=\sum_{p\geqslant q}F_q(p)t^{p-q}$ a word with $k$ ones
contributes its tabulated value times $t^{2d-2q}u^k$, with
negative powers of $t$ discarded. Indeed, before truncation each
one represents an arbitrary positive run length. For example,
including reversals and \eqref{isolated}, the terms with $q=d=3$
give $2+8u+16u^2+14u^3+4u^4$. Summing over $d$ gives
\[
 G_2(t)=\frac{4-5t+2t^2}{(1-t)^3},\qquad
 G_3(t)=\frac{18-35t+30t^2-9t^3}{(1-t)^4}.
\]
Extracting the coefficient of $t^{p-q}$ proves the formulas.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}